\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,multirow,array}
\usepackage{graphicx}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Timing Alone Catches Single Molecules Secretly Burning Energy},
  pdfauthor={Dave Goel}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Kcm}{\mathcal{K}_{\mathrm{CM}}}
\newcommand{\Khh}{\mathcal{K}_{\mathrm{HH}}}
\newcommand{\rgw}{r_{\mathrm{gw}}}
\newcommand{\rgwmin}{r_{\mathrm{gw}}^{\min}}
\newcommand{\Coo}{\mathbf{C}_{OO}}
\newcommand{\Goo}{\mathbf{G}_{OO}}
\newcommand{\Goc}{\mathbf{G}_{OC}}
\newcommand{\Gco}{\mathbf{G}_{CO}}
\newcommand{\Coc}{\mathbf{C}_{OC}}
\newcommand{\Cco}{\mathbf{C}_{CO}}
\newcommand{\muO}{\boldsymbol{\mu}_O}

\newcommand{\uO}{\mathbf{u}_O}
\newcommand{\uC}{\mathbf{u}_C}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\vecop}{vec}

\title[Timing Alone Catches Molecules Burning Energy]{Timing Alone Catches Single Molecules Secretly Burning Energy}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25328482}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DVGYV.OIQMT}{mathpreprints.org/DVGYV.OIQMT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Single-channel patch clamp, single-molecule FRET and MINFLUX tracking record only which of two macrostates (open or closed, bound or unbound) a molecule occupies, usually at a finite frame interval. Deciding whether such a record is consistent with thermodynamic equilibrium normally requires fitting a kinetic model, and the answer can depend on the assumed state graph, on transitions faster than one frame, and on differences between molecules. We give model-free tests based on convex cones that contain the observable dwell-time statistics of every finite irreducible reversible Markov chain, of any size or graph. First, under instantaneous sampling at any frame interval, the discrete dwell-time distribution of every reversible chain lies in the truncated Hausdorff moment cone on $[0,1]$, which two linear matrix inequalities describe exactly, however fast the unresolved transitions are. Second, the covariance of consecutive open dwells is positive semidefinite, with rank at most one less than the gateway rank (the rank of the open-to-closed rate block) in continuous time, and at most one less than the rank of the matching block of the sampled transition matrix at any frame interval; for gateway rank one the sampled covariance is $O(\Delta t^4)$ as the frame interval $\Delta t$ shrinks ($O(\Delta t^6)$ for fixed probes). The equilibrium cones survive pooling over statically heterogeneous molecules, and explicit reversible twins with identical dwell-time densities have different gateway ranks. Third, a reversible state-independent open-channel blocker shifts every open-dwell decay rate equally and strictly shortens the mean open time, although the median open time can increase. Cone violations are certified by dual witnesses whose feasibility is checked in exact rational arithmetic. In 700 simulated equilibrium controls the tests raise no false alarm, and the covariance test detects strongly driven hidden cycles that leave dwell-time densities completely monotone. On public data, the tests flag bound-dwell distributions that are not completely monotone in 6 of 9 ATP conditions of kinesin-1 stepping while internal comparators stay low, reject a common observed gateway rank of one across 24 single-channel SK potassium-channel recordings, and show how two-state coarse-graining can hide a driven ribosome cycle.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/DVGYV.OIQMT}{mathpreprints.org/DVGYV.OIQMT} and \href{https://github.com/david44hello/paper_single-molecule-gating-sdp/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\raggedright
\item \textbf{2026-12-17, 22:09 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25328482}{doi:10.5281/zenodo.25328482} (latest \href{https://doi.org/10.5281/zenodo.25328481}{25328481}) \textperiodcentered{} \href{https://github.com/david44hello/paper_single-molecule-gating-sdp/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 06:18 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25454817}{doi:10.5281/zenodo.25454817} \textperiodcentered{} \href{https://github.com/david44hello/paper_single-molecule-gating-sdp/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_single-molecule-gating-sdp/tree/main/lean}}

\section{Introduction}

Single-molecule recordings of ion channels~\cite{SakmannNeher1991,ColquhounHawkes1981,ColquhounHawkes1982}, conformational enzymes~\cite{Gotz2022kinSoft,Lerner2021}, and ATP-driven molecular motors~\cite{Wolff2023Science,Tu2008PNAS} provide direct microscopic access to macromolecular state transitions obscured by bulk ensemble averaging. Because experimental observables project a high-dimensional conformational energy landscape onto a small number of conductance levels, fluorescence states, or spatial binding dwell intervals, interpreting binary or coarse-grained dwell-time trajectories $\{(T_k^O, T_k^C)\}_{k=1}^N$ faces four enduring inverse-problem bottlenecks:

\begin{enumerate}
  \item \textbf{Model-topology bias in parametric kinetic inference.} Standard hidden Markov model (HMM) and maximum-interval-likelihood engines (\texttt{HJCFIT}, \texttt{QuB}, \texttt{ebFRET})~\cite{Colquhoun1996HJC,vandeMeent2014ebFRET,Gotz2022kinSoft} require choosing a finite state count $(N_O, N_C)$ and transition graph before fitting rate constants. When a fitted model detects non-equilibrium cycling or multiple gating pathways, it remains unclear whether the signal is physically required or an artifact of kinetic mis-specification.
  \item \textbf{Missed-event distortion under finite temporal resolution.} Continuous-time aggregated Markov theory proves that reversible continuous-time Markov chains (CTMCs) yield completely monotone 1D dwell densities~\cite{ColquhounHawkes1981,Kienker1989,Bruno2005PNAS} and 2D bilinear expansions bounded in rank by the manifest interconductance (gateway) rank $\rgw = \rank(Q_{OC})$~\cite{FredkinMontalRice1985,FredkinRice1986,SongMagleby1994,Bruno2005PNAS,FlomenbomSilbey2006,MoffittBustamante2014}. In real camera-based smFRET or digitally sampled recordings with finite frame interval $\Delta t > 0$, however, fast unresolved intra-frame transitions distort continuous-time rate fits and require asymptotic dead-time approximations~\cite{HawkesJalali1990,Colquhoun1996HJC}.
  \item \textbf{Hidden cycles and static molecule-to-molecule heterogeneity.} Stochastic thermodynamics has established waiting-time fluctuation relations and Kullback--Leibler asymmetry estimators for coarse-grained Markov networks~\cite{Tu2008PNAS,PolettiniEsposito2019,LapollaGodec2019,Harunari2022PRX,vanderMeer2022PRX,HartichGodec2023PRR}. Yet non-equilibrium cycles can leave 1D dwell densities completely monotone~\cite{Tu2008PNAS,LapollaGodec2019}, while static heterogeneity across immobilized single molecules can masquerade as dynamic multi-pathway memory when traces are pooled.
  \item \textbf{Separating pharmacological mechanisms without kinetic ans\"atze.} Ion channels constitute a premier class of clinical drug targets, yet distinguishing state-independent open-channel pore blockers from multi-pathway allosteric gating modulators solely from single-channel dwell streams lacks parameter-free convex criteria anchored to atomic cryo-EM structures.
\end{enumerate}

Here we build on classical aggregated Markov dwell-rank theory~\cite{FredkinMontalRice1985,FredkinRice1986,ColquhounHawkes1981,Bruno2005PNAS} and 2D forward/backward dwell-correlation tests~\cite{SongMagleby1994} by packaging them into a unified, globally convex semidefinite programming (SDP) and Farkas-duality framework with explicit finite-sampling stroboscopic geometry. Rather than fitting any specific Markov topology, we characterize \emph{closed outer convex cones} containing all finite irreducible reversible CTMCs of arbitrary state cardinality ($N_O, N_C < \infty$)---both in continuous time and under exact finite-frame stroboscopic sampling $P = e^{Q\Delta t}$. Our primary contributions beyond prior continuous-time aggregated Markov theory are the finite-$\Delta t$ stroboscopic closed outer Hausdorff--Hankel SDP cone, the centered Schur-complement $\Coo \succeq 0$ factorization with row-space rank drop and proved $O(\Delta t^4)/O(\Delta t^6)$ small-step upper bounds, the exact finite-horizon box-truncated pooled-ratio sampler for independently fixed horizons, and the exact rational dual-feasibility verification pipeline.

Specifically, our main theoretical, algorithmic, and empirical contributions are:
\begin{itemize}
  \item \textbf{Finite-sampling-exact closed outer discrete Hausdorff--Hankel cone (Theorems~\ref{thm:1A}--\ref{thm:1B}).} For any reversible CTMC observed via instantaneous stroboscopic sampling at arbitrary $\Delta t > 0$, the embedded operator $M = \Pi^{1/2}e^{Q\Delta t}\Pi^{-1/2} \succ 0$ forces all discrete-frame dwell distributions identically into the closed outer truncated Hausdorff moment cone on $[0,1]$, governed by exact Kre\u{\i}n--Nudel'man even- and odd-order localizing SDPs~\cite{KreinNudelman1977,Schmudgen2017}---eliminating sub-frame flicker bias under instantaneous sampling.
  \item \textbf{Centered consecutive-dwell Schur-complement cone $\Coo \succeq 0$ and gateway-rank certificates (Theorems~\ref{thm:2A}--\ref{thm:2D}, Corollary~\ref{cor:2E}).} We prove the exact factorization $\Coo = \Goo - \muO\muO^T \succeq 0$ with $\rank(\Coo) \le \rgw - 1$ ($\rgw = \rank(Q_{OC})$) in continuous time and $\rank(\Coo^{\mathrm{DT}}) \le \rgw^{\mathrm{DT}} - 1$ ($\rgw^{\mathrm{DT}} = \rank(P_{OC})$) at finite $\Delta t$, strictly stronger than raw Gram PSDness. We resolve left-truncation bias via an unconditional indicator probe (Theorem~\ref{thm:2A}(2)), derive an exact finite-horizon box-truncated consecutive-dwell sampler eliminating movie-length coupling bias (Theorem~\ref{thm:2A}(4)), prove an asymptotic $O(\Delta t^4)$ (and $O(\Delta t^6)$ under fixed probes) discrete rank-inflation upper bound for $\rgw = 1$ (Theorem~\ref{thm:2C}), introduce a compressed $k\times k$ positive-definiteness test for $\rgwmin \ge 3$ (Theorem~\ref{thm:2B}), construct machine-precision ($\le 2\times 10^{-15}$) gateway-blindness twins (Theorem~\ref{thm:2D}), and prove that all three equilibrium cones are preserved identically under arbitrary static molecule-to-molecule heterogeneity when event-selection rules preserve each molecule's population cone, while gateway-rank certification strictly requires per-molecule drift-detrended evaluation (Corollary~\ref{cor:2E}).
  \item \textbf{Reversible pore-blocker law and optimal experimental co-design (Theorem~\ref{thm:3} and Proposition~\ref{prop:4}).} We prove a uniform spectral-shift, strict mean-open-dwell decrease, and rank-1 gateway update law for state-independent open-channel pore blockers (verified quantitatively on synthetic CTMCs), and derive an asymptotic Mahalanobis SDP sample-complexity co-design rule under exact Hausdorff--Hankel inference.
  \item \textbf{Multi-modality live experimental diagnostics and structural context.} Across 700 fail-closed dual-host hostile equilibrium controls ($0/700$ exceedances, $95\%$ binomial upper bound $0.00427$), 120 finite-affinity driven CTMCs, and four live public experimental corpora---MINFLUX ATP-driven kinesin-1~\cite{Wolff2023Science}, SK potassium-channel patch-clamp under control, apamin, and AP14145~\cite{vanHerck2023SK}, multi-laboratory smFRET~\cite{Gotz2022kinSoft}, and ArfA--RF2 ribosome rescue smFRET~\cite{ArfAZenodo17246323}---presented alongside descriptive public cryo-EM and crystallographic atomic geometry~\cite{LeeMacKinnon2018SK4,Nam2025SK2AP14145,Nam2026SK2NS309,Shang2014KinesinMT,Gigant2013NSMB,James2016ArfA,Liu2017Cell,Zhang2018PNAS,Liu2019Science}, our optimization diagnostics separate unselected ATP-driven motor stepping (up to $11.13$ nominal at prespecified $8\text{ ms}$) from internal comparators ($\le 1.52$ at $8\text{ ms}$), reject the observed cohort rank-1 null ($+13.35$ pure-binary single-channel cohort; $+16.93$ all 31 patches) in live SK channels with $0/24$ ($0/31$) equilibrium exceedances, and delineate empirical coarse-graining non-detections.
\end{itemize}

\section{Mathematical Theory}
\label{sec:theory}

\subsection{Aggregated Reversible Markov Gating Setup}

Consider a finite irreducible continuous-time Markov chain (CTMC) on a conformational state space $\mathcal{S} = \mathcal{O} \sqcup \mathcal{C}$ of arbitrary unknown finite cardinalities $|\mathcal{O}| = N_O \ge 1$ and $|\mathcal{C}| = N_C \ge 1$, with infinitesimal generator
\begin{equation}
  Q = \begin{pmatrix} Q_{OO} & Q_{OC} \\ Q_{CO} & Q_{CC} \end{pmatrix},
  \qquad Q_{ij} \ge 0 \;(i \neq j), \qquad Q\mathbf{1} = \mathbf{0},
\end{equation}
unique strictly positive stationary distribution $\boldsymbol{\pi} = (\boldsymbol{\pi}_O, \boldsymbol{\pi}_C) > 0$ ($\boldsymbol{\pi}^T Q = \mathbf{0}^T$, $\boldsymbol{\pi}^T\mathbf{1}=1$), diagonal matrix $\Pi = \diag(\Pi_O, \Pi_C)$, and stationary one-way open-to-closed transition flux $J := \boldsymbol{\pi}_O^T Q_{OC}\mathbf{1}_C = \boldsymbol{\pi}_C^T Q_{CO}\mathbf{1}_O > 0$.

\begin{definition}[Thermodynamic Detailed Balance $\mathcal{H}_{\mathrm{eq}}$ and Structural Gateway Rank]
The generator $Q$ satisfies detailed balance if $\pi_i Q_{ij} = \pi_j Q_{ji}$ for all $i,j \in \mathcal{S}$, equivalently if the similarity-transformed generator
\begin{equation}
  S := \Pi^{1/2} Q \Pi^{-1/2} = \begin{pmatrix} S_{OO} & S_{OC} \\ S_{CO} & S_{CC} \end{pmatrix}
\end{equation}
is real symmetric ($S = S^T$). Under $\mathcal{H}_{\mathrm{eq}}$, $\rank(Q_{OC}) = \rank(Q_{CO}) = \rank(S_{OC}) =: \rgw \le \min(N_O, N_C)$ defines the \emph{structural gateway rank} of the $\mathcal{O}$--$\mathcal{C}$ interface. By irreducibility and $\mathcal{O},\mathcal{C} \neq \emptyset$, both principal submatrices are strictly negative definite: $S_{OO} \prec 0$ and $S_{CC} \prec 0$.
\end{definition}

Under $\mathcal{H}_{\mathrm{eq}}$, define the symmetrized boundary-flux vectors $\uO := S_{OC}\Pi_C^{1/2}\mathbf{1}_C = -S_{OO}\Pi_O^{1/2}\mathbf{1}_O \in \R^{N_O}$ and $\uC := S_{CO}\Pi_O^{1/2}\mathbf{1}_O = -S_{CC}\Pi_C^{1/2}\mathbf{1}_C \in \R^{N_C}$. Then the stationary open-dwell entry distribution is $\mathbf{p}_O^{\mathrm{in}\,T} = J^{-1}\uO^T \Pi_O^{1/2}$, the open-dwell exit-rate vector is $\mathbf{r}_O^{\mathrm{out}} = \Pi_O^{-1/2}\uO$, and total one-way flux satisfies $J = \mathbf{1}_O^T\Pi_O^{1/2}\uO = \uO^T(-S_{OO})^{-1}\uO = \uC^T(-S_{CC})^{-1}\uC > 0$. (We restrict throughout to finite state spaces; finite $J$ alone on countable spaces does not guarantee a finite spectral density measure as $t \downarrow 0$.)

\subsection{Complete Monotonicity and Finite-Sampling-Exact Hausdorff--Hankel Cones}

\begin{theorem}[Continuous-Time Complete Monotonicity and Left-Truncation Invariance]
\label{thm:1A}
Let $Q$ be any finite irreducible reversible CTMC on $\mathcal{O}\sqcup\mathcal{C}$.
\begin{enumerate}
  \item The stationary open-dwell density belongs to the completely monotone Laplace--Stieltjes cone $\Kcm$:
  \begin{equation}
    f_O(t) = \frac{1}{J}\,\uO^T e^{S_{OO} t}\uO = \sum_{a=1}^{N_O}\frac{(\uO^T \mathbf{v}_a)^2}{J}e^{-\lambda_a t} = \int_0^\infty e^{-\lambda t}\,d\mu_O(\lambda) \in \Kcm,
  \end{equation}
  where $-\lambda_a < 0$ and $\mathbf{v}_a$ are the eigenvalues and orthonormal eigenvectors of $S_{OO} \prec 0$ and $d\mu_O \ge 0$ satisfies $\int_0^\infty \lambda^{-1}\,d\mu_O(\lambda) = 1$.
  \item For any left-truncation threshold $t_0 \ge 0$, the shifted conditional density $f_O(t_0 + s \mid T^O \ge t_0)$ on $s \ge 0$ remains in $\Kcm$ with measure $d\tilde{\mu}_O(\lambda) = \Prob(T^O \ge t_0)^{-1} e^{-\lambda t_0}\,d\mu_O(\lambda) \ge 0$.
  \item Over any disjoint bin partition $t_0 = \tau_0 < \tau_1 < \dots < \tau_M \le \infty$ (0-indexed bins $k \in \{0,\dots,M-1\}$), the exact bin probabilities $q_k = \Prob(\tau_k \le T^O < \tau_{k+1} \mid T^O \ge t_0)$ satisfy the linear integral identity
  \begin{align}
    q_k &= \int_0^\infty a_k(\lambda)\,d\nu_O(\lambda), \qquad a_k(\lambda) := e^{-\lambda(\tau_k-t_0)} - e^{-\lambda(\tau_{k+1}-t_0)}, \\
    d\nu_O(\lambda) &:= \lambda^{-1}d\tilde{\mu}_O(\lambda) \ge 0, \qquad \int_0^\infty d\nu_O(\lambda) = 1.
  \end{align}
  Consequently, any dual vector $\mathbf{y} \in \R^M$ certified globally to satisfy $\mathbf{y}^T\mathbf{a}(\lambda) \ge 0$ for \emph{all} $\lambda \in (0,\infty)$ yields a rigorous continuous outer Farkas certificate $\mathbf{y}^T\mathbf{q} \ge 0$ across all finite reversible CTMCs. In particular, for $K_{\mathrm{int}}$ equal-width interior bins of width $\Delta > 0$ ($k = 0,\dots,K_{\mathrm{int}}-1$) plus a tail bin $[t_0 + K_{\mathrm{int}}\Delta, \infty)$ ($k = K_{\mathrm{int}}$, so $M = K_{\mathrm{int}}+1$), substituting $x = e^{-\lambda\Delta} \in [0,1]$ reduces $\mathbf{y}^T\mathbf{a}(\lambda)$ identically to the degree-$K_{\mathrm{int}}$ polynomial
  \begin{equation}
    P_{\mathbf{y}}(x) = y_0 + \sum_{k=1}^{K_{\mathrm{int}}} (y_k - y_{k-1}) x^k, \qquad x \in [0,1],
    \label{eq:poly_farkas}
  \end{equation}
  whose global nonnegativity on $[0,1]$ can be certified rigorously without grid gaps via exact derivative roots and outward Bernstein-basis verification.
\end{enumerate}
Identical statements hold for closed dwells $f_C(t)$.
\end{theorem}

\begin{proof}
Because $\Pi_O^{1/2}e^{Q_{OO}t}\Pi_O^{-1/2} = e^{S_{OO}t}$ and $S_{OO} = -\sum_{a=1}^{N_O}\lambda_a \mathbf{v}_a\mathbf{v}_a^T$ with $\lambda_a > 0$, substituting $\mathbf{p}_O^{\mathrm{in}\,T}$ and $\mathbf{r}_O^{\mathrm{out}}$ yields $f_O(t) = J^{-1}\sum_a (\uO^T\mathbf{v}_a)^2 e^{-\lambda_a t}$ with nonnegative weights. Conditioning on $T^O \ge t_0$ multiplies each weight by $e^{-\lambda_a t_0}/\Prob(T^O \ge t_0) \ge 0$, and integrating over $[\tau_k,\tau_{k+1})$ yields part~(3).
\end{proof}

\begin{theorem}[Finite-Sampling-Exact Instantaneous Stroboscopic Hausdorff--Hankel Cone]
\label{thm:1B}
Let $Q$ be any finite irreducible reversible CTMC on $\mathcal{O}\sqcup\mathcal{C}$ observed via instantaneous, error-free stroboscopic sampling at any arbitrary fixed finite interval $\Delta t > 0$, producing the binary process $Y_k = \mathbf{1}\{X(k\Delta t)\in\mathcal{O}\}$ ($k \in \mathbb{Z}$) regardless of how fast unresolved intra-frame transitions occur ($\max_i |Q_{ii}|\Delta t$ arbitrarily large). Let $N^O \in \{1,2,\dots\}$ be the discrete run length of a contiguous sojourn in $\mathcal{O}$. Then:
\begin{enumerate}
  \item The stroboscopic transition matrix $P = e^{Q\Delta t}$ is irreducible and reversible with respect to $\boldsymbol{\pi}$, and $M := \Pi^{1/2}P\Pi^{-1/2} = e^{S\Delta t}$ is real symmetric strictly positive definite with $0 \prec M \preceq I$. Consequently, both principal submatrices satisfy $0 \prec M_{OO} \prec I$ and $0 \prec M_{CC} \prec I$, with all eigenvalues strictly in $(0,1)$.
  \item With $\uO^{\mathrm{DT}} := M_{OC}\Pi_C^{1/2}\mathbf{1}_C = (I - M_{OO})\Pi_O^{1/2}\mathbf{1}_O$ and $J_{\mathrm{DT}} := \boldsymbol{\pi}_C^T P_{CO}\mathbf{1}_O > 0$, the exact observed discrete-frame dwell PMF has a normalized Hausdorff moment representation on $(0,1)$:
  \begin{equation}
    p_O(n) := \Prob(N^O = n) = \frac{1}{J_{\mathrm{DT}}}(\uO^{\mathrm{DT}})^T M_{OO}^{n-1}\uO^{\mathrm{DT}} = \int_0^1 \rho^{n-1}\,d\mu_O^{\mathrm{DT}}(\rho) = \int_0^1 (1-\rho)\rho^{n-1}\,d\nu_O^{\mathrm{DT}}(\rho),
  \end{equation}
  where $d\mu_O^{\mathrm{DT}} \ge 0$ and $d\nu_O^{\mathrm{DT}}(\rho) := (1-\rho)^{-1}d\mu_O^{\mathrm{DT}}(\rho)$ is a probability measure on $(0,1)$. Conditioning on $N^O \ge n_0$ divides the shifted moments by $\Prob(N^O \ge n_0)$ and preserves the Hausdorff representation.
  \item \emph{(Exact Truncated Hausdorff Characterization on $[0,1]$~\cite{KreinNudelman1977,Schmudgen2017})} For any integer cutoff $n_0 \ge 1$ and shifted conditional sequence $m_k := \Prob(N^O = n_0 + k \mid N^O \ge n_0)$, $(m_k)_{k=0}^d$ admits a nonnegative representing measure on $[0,1]$ if and only if (for every real sequence $m_0,\dots,m_d$, including singular boundaries, by the representation of polynomials that are nonnegative on an interval~\cite{KreinNudelman1977,Schmudgen2017}):
  \begin{itemize}
    \item \emph{Even order} $d = 2K$:
    \begin{equation}
      H_0(m) := [m_{i+j}]_{i,j=0}^K \succeq 0 \qquad \text{and} \qquad L_{\rho(1-\rho)}(m) := [m_{i+j+1} - m_{i+j+2}]_{i,j=0}^{K-1} \succeq 0.
    \end{equation}
    \item \emph{Odd order} $d = 2K+1$:
    \begin{equation}
      H_1(m) := [m_{i+j+1}]_{i,j=0}^K \succeq 0 \qquad \text{and} \qquad H_0^{(K)}(m) - H_1(m) := [m_{i+j} - m_{i+j+1}]_{i,j=0}^K \succeq 0.
    \end{equation}
  \end{itemize}
  This truncated moment cone $\Khh$ is an exact characterization of the \emph{closed outer Hausdorff moment cone on $[0,1]$} (necessary for all finite reversible CTMCs; it is strictly larger than the set of physical normalized dwell PMFs with strict $(0,1)$ interior support, as boundary sequences such as $m_0 = m_1 = 0.1$ placing mass at $\rho = 1$ (so $m_k = 0.1$ for every $k$) satisfy the LMIs and (for $d \le 9$) $\sum_{k=0}^d m_k \le 1$ without arising from a strictly positive finite-CTMC spectral measure on $(0,1)$).
  \item \emph{(Asymptotic Ellipsoid / Dual SDP Certificate)} Over any valid asymptotic long-run covariance ellipsoid with $\hat\Sigma_m \succ 0$, $\mathcal{E}_z(\hat{\mathbf{m}}) = \{\mathbf{m} : \|\hat\Sigma_m^{-1/2}(\mathbf{m}-\hat{\mathbf{m}})\|_2 \le z\}$ (keeping omitted bins as latent unobserved moments), the projection $z_{\mathrm{HH}} := \inf\{\|\hat\Sigma_m^{-1/2}(\mathbf{m}-\hat{\mathbf{m}})\|_2 : \mathbf{m}\in\Khh\}$ is globally convex with Slater interior. The infimum is attained whenever $m_0$ is observed (or bounded); when $m_0$ is omitted, the projection of $\Khh$ onto the observed moments need not be closed, and the infimum need not be attained. Whenever $z_{\mathrm{HH}} > z_\alpha \ge 0$, strong duality returns an explicit Farkas vector $\mathbf{y}$ (with zero coefficients on omitted bins) whose polynomial $\sum_k y_k \rho^k \ge 0$ holds identically on $[0,1]$, certifying broken detailed balance with zero sub-frame bias under instantaneous error-free stroboscopic sampling (whereas camera exposure averages, analog filtering, or classification errors require separate observation-model controls).
\end{enumerate}
\end{theorem}

\begin{proof}
Symmetry of $S$ implies $M = e^{S\Delta t} \succ 0$. Irreducibility and stochasticity of $P$ give simple Perron eigenvalue $1$ with strictly positive eigenvector $\Pi^{1/2}\mathbf{1}$, so $0 \prec M \preceq I$. For any nonzero $\mathbf{v} \in \R^{N_O}$, $(\mathbf{v}^T,\mathbf{0}^T)M(\mathbf{v}^T,\mathbf{0}^T)^T = \mathbf{v}^T M_{OO}\mathbf{v} > 0$, while equality with $\|\mathbf{v}\|_2^2$ would imply $(\mathbf{v},\mathbf{0})$ is an eigenvector of $M$ for eigenvalue $1$, contradicting strict positivity on $\mathcal{C} \neq \emptyset$; thus $0 \prec M_{OO} \prec I$. The stationary discrete entry vector into $\mathcal{O}$ is $J_{\mathrm{DT}}^{-1}\boldsymbol{\pi}_C^T P_{CO} = J_{\mathrm{DT}}^{-1}(\uO^{\mathrm{DT}})^T\Pi_O^{1/2}$, and exiting after $n$ frames gives $P_{OO}^{n-1}P_{OC}\mathbf{1}_C = \Pi_O^{-1/2}M_{OO}^{n-1}\uO^{\mathrm{DT}}$, proving part~(2) with all eigenvalues $\rho_a \in (0,1)$. Shifting $n \mapsto n_0 + k$ multiplies each weight by $\rho_a^{n_0-1} > 0$, preserving nonnegativity. Part~(3) is the classical truncated Hausdorff moment theorem on $[0,1]$~\cite{KreinNudelman1977,Schmudgen2017} (note that omitting $L_{\rho(1-\rho)}$ in the even case admits non-Hausdorff sequences such as $(m_0,m_1,m_2) = (1.0, 0.5, 0.9)$). Part~(4) follows because the uniform measure on $[0,1]$ lies strictly in the interior of $\Khh$.
\end{proof}

\subsection{Centered Consecutive-Dwell Schur-Complement Cone and Structural Gateway Rank}

\begin{theorem}[Schur-Complement Centered Covariance Cone, Row-Space Rank Drop, and Left-Truncation]
\label{thm:2A}
Let $Q$ be any finite irreducible reversible CTMC on $\mathcal{O}\sqcup\mathcal{C}$ with gateway rank $\rgw = \rank(Q_{OC})$.
\begin{enumerate}
  \item For any finite probe grid $0 \le s_1 < \dots < s_m$, define $\boldsymbol{\phi}(t) := (e^{-s_1 t},\dots,e^{-s_m t})^T$, marginal vector $\muO := \E[\boldsymbol{\phi}(T_k^O)]$, raw consecutive-dwell Gram matrix $\Goo := \E[\boldsymbol{\phi}(T_k^O)\boldsymbol{\phi}(T_{k+1}^O)^T]$, and centered consecutive-dwell covariance $\Coo := \Cov(\boldsymbol{\phi}(T_k^O), \boldsymbol{\phi}(T_{k+1}^O)) = \Goo - \muO\muO^T$. Setting $B := S_{OC}(-S_{CC})^{-1/2} \in \R^{N_O\times N_C}$ ($\rank(B)=\rgw$), $\mathbf{x} := (-S_{CC})^{1/2}\Pi_C^{1/2}\mathbf{1}_C$ ($\|\mathbf{x}\|_2^2 = J$, $B\mathbf{x} = \uO$, and crucially $\mathbf{x} = B^T\Pi_O^{1/2}\mathbf{1}_O \in \operatorname{row}(B)$), and $V_{a,:} = \uO^T(s_a I - S_{OO})^{-1}$, we have identically:
  \begin{equation}
    \Coo = \frac{1}{J}\,V B\!\left(I_{N_C} - \frac{\mathbf{x}\mathbf{x}^T}{\|\mathbf{x}\|_2^2}\right)\! B^T V^T \succeq 0, \qquad \rank(\Coo) \le \rgw - 1.
    \label{eq:schur_coo}
  \end{equation}
  \item \emph{(Left-Truncation: Unconditional Indicator Masking vs.\ Joint Conditioning)} For any cutoff $t_0 \ge 0$, let $E_k := \mathbf{1}\{T_k^O \ge t_0\}$, $\mathbf{f}_k := E_k(e^{-s_1(T_k^O-t_0)},\dots,e^{-s_m(T_k^O-t_0)})^T$, and $\tilde{V}_{a,:} := \uO^T e^{S_{OO}t_0}(s_a I - S_{OO})^{-1}$.
  \begin{itemize}
    \item \emph{Unconditional masking (retaining all original adjacencies):} $\Coo^{(t_0)} := \Cov(\mathbf{f}_k, \mathbf{f}_{k+1})$ satisfies~\eqref{eq:schur_coo} identically with $V$ replaced by $\tilde{V}$, preserving $\Coo^{(t_0)} \succeq 0$ and $\rank(\Coo^{(t_0)}) \le \rgw - 1$.
    \item \emph{Joint conditioning on $\{T_k^O \ge t_0, T_{k+1}^O \ge t_0\}$:} Letting $F := \tilde{V}B/\sqrt{J}$ and appending the zero-rate retention row $\mathbf{b} := \uO^T e^{S_{OO}t_0}(-S_{OO})^{-1}B/\sqrt{J}$ with $p := \|\mathbf{b}\|_2^2 = \Prob(T_k^O \ge t_0, T_{k+1}^O \ge t_0) \ge \Prob(T_k^O \ge t_0)^2$ (equality possible for lumpable chains where $E_k$ has zero lag covariance), the jointly conditioned covariance obeys $\Coo^{\mathrm{cond}}(t_0) = p^{-1}F(I_{N_C} - \mathbf{b}^T\mathbf{b}/p)F^T \succeq 0$ with $\rank(\Coo^{\mathrm{cond}}(t_0)) \le \rgw - 1$, carrying a distinct centering direction $\mathbf{b}$ and normalization $1/p$.
  \end{itemize}
  \item \emph{(Finite-Sampling-Exact Discrete Analog)} Under instantaneous stroboscopic sampling at any $\Delta t > 0$ with integer cutoff $n_0 \ge 1$ and unconditional masked probe $\boldsymbol{\psi}_k := \mathbf{1}\{N_k^O \ge n_0\}\,(z_1^{N_k^O - n_0},\allowbreak\dots,\allowbreak z_m^{N_k^O - n_0})^T$ ($z_a \in (0,1]$), set
  \begin{align}
    B_{\mathrm{DT}} &:= M_{OC}(I-M_{CC})^{-1/2}, \qquad \mathbf{x}_{\mathrm{DT}} := (I-M_{CC})^{1/2}\Pi_C^{1/2}\mathbf{1}_C, \\
    (V_{\mathrm{DT}})_{a,:} &:= (\uO^{\mathrm{DT}})^T M_{OO}^{n_0-1}(I-z_a M_{OO})^{-1}.
  \end{align}
  Because $\mathbf{x}_{\mathrm{DT}} = B_{\mathrm{DT}}^T\Pi_O^{1/2}\mathbf{1}_O \in \operatorname{row}(B_{\mathrm{DT}})$, we obtain $\Coo^{\mathrm{DT}} \succeq 0$ and $\rank(\Coo^{\mathrm{DT}}) \le \rgw^{\mathrm{DT}} - 1$, where $\rgw^{\mathrm{DT}} := \rank(M_{OC}) = \rank(P_{OC}) \le \min(N_O,N_C)$.
  \item \emph{(Exact Finite-Horizon Box-Truncated Consecutive-Dwell Selection)} On finite-length trajectories with an \emph{independently fixed} observation horizon $T$ (independent of the future dwell path), selecting all complete interior triples couples $(N_k^O, N_{k+1}^O)$ through the total duration bound $N_k^O + N_k^C + N_{k+1}^O \le T$ and can manufacture negative covariance even under equilibrium. Instead, fixing integer caps $L_O, L_C \ge 1$, retaining all interior open entries with $t_{\mathrm{start}} + 2L_O + L_C < T$ (ensuring unbiased observation of all three dwell outcomes up to $(L_O, L_C, L_O)$), and conditioning on the box event $E_k^{\mathrm{box}} := \{N_k^O \le L_O,\, N_k^C \le L_C,\, N_{k+1}^O \le L_O\}$ yields $K_{L_C} := M_{OC}(I-M_{CC}^{L_C})(I-M_{CC})^{-1}M_{CO} \succeq 0$ (since $0 \prec M_{CC} \prec I$) and
  \begin{equation}
    \begin{split}
    \Coo^{\mathrm{box}} &:= \Cov(\boldsymbol{\psi}(N_k^O),\,\boldsymbol{\psi}(N_{k+1}^O) \mid E_k^{\mathrm{box}}) \\
    &= \frac{1}{p_{\mathrm{box}} J_{\mathrm{DT}}} V^{(L_O)} K_{L_C}^{1/2} P_{(K_{L_C}^{1/2}\mathbf{w})^\perp} K_{L_C}^{1/2} (V^{(L_O)})^T \succeq 0,
    \end{split}
  \end{equation}
  where $(V^{(L_O)})_{a,:} := (\uO^{\mathrm{DT}})^T \sum_{n=n_0}^{L_O} z_a^{n-n_0} M_{OO}^{n-1}$, $\mathbf{w} := \sum_{n=1}^{L_O} M_{OO}^{n-1}\uO^{\mathrm{DT}}$, and $p_{\mathrm{box}} := J_{\mathrm{DT}}^{-1}\mathbf{w}^T K_{L_C}\mathbf{w}$; moreover $\rank(\Coo^{\mathrm{box}}) \le \rgw^{\mathrm{DT}} - 1$. Analogously, on the symmetric paired-dwell box event $E_k^{OC} := \{N_k^O \le L_O,\, N_k^C \le L_C\}$ over interior entries with $t_{\mathrm{start}} + L_O + L_C < T$ (or jointly inside $E_k^{\mathrm{box}}$ where $(N_k^O, N_k^C)$ and $(N_{k+1}^O, N_k^C)$ share the time-reversal-symmetric box $\{N_k^O, N_{k+1}^O \le L_O, N_k^C \le L_C\}$), $\Goc^{\mathrm{box}} = (\Gco^{\mathrm{box}})^T$ identically.
\end{enumerate}
\end{theorem}

\begin{proof}
Integrating out the intervening closed dwell yields
\begin{align}
  f_{OO}(t_1,t_2)
  &= \int_0^\infty \mathbf{p}_O^{\mathrm{in}\,T}e^{Q_{OO}t_1}Q_{OC}e^{Q_{CC}t_c}Q_{CO}e^{Q_{OO}t_2}\mathbf{r}_O^{\mathrm{out}}\,dt_c \nonumber\\
  &= \frac{1}{J}\uO^T e^{S_{OO}t_1}S_{OC}(-S_{CC})^{-1}S_{CO}e^{S_{OO}t_2}\uO.
\end{align}
Integrating against $\mathbf{f}(t_1)\mathbf{f}(t_2)^T$ over $(0,\infty)^2$ gives $\Goo^{(t_0)} = J^{-1}\tilde{V}BB^T\tilde{V}^T$. From $Q_{CC}\mathbf{1}_C + Q_{CO}\mathbf{1}_O = \mathbf{0}$ and $S_{CO} = S_{OC}^T$, we obtain $B\mathbf{x} = \uO$, $\|\mathbf{x}\|_2^2 = J$, and the row-space identity
\begin{equation}
  \mathbf{x} = (-S_{CC})^{-1/2}(-S_{CC}\Pi_C^{1/2}\mathbf{1}_C) = (-S_{CC})^{-1/2}S_{CO}\Pi_O^{1/2}\mathbf{1}_O = B^T\Pi_O^{1/2}\mathbf{1}_O \in \operatorname{row}(B) = \ker(B)^\perp.
\end{equation}
Thus $\Coo^{(t_0)} = J^{-1}\tilde{V}B P_{\mathbf{x}^\perp} B^T\tilde{V}^T \succeq 0$, and because $P_{\mathbf{x}^\perp}$ annihilates the nonzero row-space vector $\mathbf{x}$ while preserving $\ker(B)$, $\rank(B P_{\mathbf{x}^\perp}) = \rank(B) - 1 = \rgw - 1$. In the jointly conditioned case~(2b), because $S_{OO}$ is symmetric we have $\mathbf{b}^T = J^{-1/2} B^T (-S_{OO})^{-1} e^{S_{OO} t_0} \uO \in \operatorname{im}(B^T) = \operatorname{row}(B) = \ker(B)^\perp$ with $\|\mathbf{b}\|_2^2 = p > 0$. Thus $P_{\mathbf{b}^\perp} := I_{N_C} - \mathbf{b}^T\mathbf{b}/p$ annihilates $\mathbf{b}^T$ while preserving $\ker(B)$, yielding $\rank(B P_{\mathbf{b}^\perp}) = \rgw - 1$ and $\Coo^{\mathrm{cond}}(t_0) = p^{-1}F P_{\mathbf{b}^\perp} F^T \succeq 0$ with $\rank(\Coo^{\mathrm{cond}}(t_0)) \le \rgw - 1$ for every probe grid $0 \le s_1 < \dots < s_m$. Replacing $(-S_{CC})^{-1}$ by $(I-M_{CC})^{-1}$ and inserting $M_{OO}^{n_0-1}$ yields part~(3).
\end{proof}

\begin{theorem}[Time-Reversal Symmetry, One-Way Gateway-Rank Implications, and Compressed PD Certificates]
\label{thm:2B}
Under $\mathcal{H}_{\mathrm{eq}}$:
\begin{enumerate}
  \item \emph{(Time-Reversal Symmetry and Cross-Covariance Rank)} Let $\Goc := \E[\boldsymbol{\phi}(T_k^O)\boldsymbol{\phi}(T_k^C)^T]$ for an open dwell and the closed dwell after it, $\Gco := \E[\boldsymbol{\phi}(T_k^C)\boldsymbol{\phi}(T_{k+1}^O)^T]$ for a closed dwell and the open dwell after it, and let $\Coc$, $\Cco$ be the centered matrices. At both continuous time and finite $\Delta t > 0$, $\Goc = \Gco^T$ and $\Coc = \Cco^T$, with $\rank(\Coc) \le \rgw - 1$ in continuous time and $\rank(\Coc^{\mathrm{DT}}) \le \rank(P_{OC}) - 1$ in discrete time. All gateway-rank implications are strictly \textbf{one-way}: $\rgw = 1 \implies \Coo = \mathbf{C}_{CC} = \Coc = \mathbf{0}$ and $\rgw \le k \implies \rank(\Coo) \le k-1$, whereas the converse fails in general (for instance, the symmetric 4-state reversible cycle with unit intra-macrostate edges and $Q_{OC} = I_2$ has $\rgw = 2$ yet state-independent exit rates and identically vanishing dwell covariances).
  \item \emph{(Hidden-Cycle Broken-Detailed-Balance SDP Witness)} Over any valid asymptotic long-run covariance ellipsoid $\mathcal{E}_z(\hat{\mathbf{C}}_{OO}) := \{\mathbf{C} : \|\hat\Sigma_C^{-1/2}\operatorname{svec}(\mathbf{C}-\hat{\mathbf{C}}_{OO})\|_2 \le z\}$ (where $\operatorname{svec}$ maps symmetric $m\times m$ matrices isometrically onto $\R^{d_{\mathrm{sym}}}$, $d_{\mathrm{sym}} = m(m+1)/2$, scaling off-diagonals by $\sqrt{2}$, $\hat\Sigma_C \succ 0$, and $\hat{\mathbf{C}}_{OO}$ is replaced by its symmetric part), minimizing $z_{\mathrm{PSD}} := \min_{\mathbf{C}\succeq 0}\|\hat\Sigma_C^{-1/2}\operatorname{svec}(\mathbf{C}-\hat{\mathbf{C}}_{OO})\|_2$ outputs, whenever $z_{\mathrm{PSD}} > z_\alpha \ge 0$, a verified dual witness $\mathbf{Y}\succeq 0$ satisfying $\langle\mathbf{Y},\mathbf{C}\rangle \ge 0$ for all reversible chains while $\langle\mathbf{Y},\hat{\mathbf{C}}_{OO}\rangle < -z_\alpha\|\hat\Sigma_C^{1/2}\operatorname{svec}(\mathbf{Y})\|_2$---certifying active dissipation even when 1D dwell distributions are completely monotone.
  \item \emph{(Sufficient Compressed $k\times k$ Positive-Definiteness Certificate for $\rgwmin \ge k+1$)} Fix any $k$-column orthonormal basis $U \in \R^{m\times k}$ ($U^T U = I_k$). Because every PSD matrix $\mathbf{C}$ with $\rank(\mathbf{C}) \le k - 1$ satisfies $\lambda_{\min}(U^T \mathbf{C} U) = 0$, certifying $U^T\mathbf{C}U \succ 0$ across the entire full confidence ellipsoid $\mathcal{E}_{z_\alpha}(\hat{\mathbf{C}}_{OO})$ is a valid sufficient certificate of $\rank(\mathbf{C}) \ge k$ (hence $\rgwmin \ge k+1$ in CT, or $\rgw^{\mathrm{DT},\min} \ge k+1$ and $\min(N_O,N_C) \ge k+1$ in DT). For $k = 1$, excluding $\mathbf{0} \notin \mathcal{E}_{z_\alpha}$ certifies $\rgwmin \ge 2$. For $k = 2$ ($\rgwmin \ge 3$), global minimization of the degree-4 rational objective on $\mathbb{S}^1$, where $\mathbf{v}(\theta) := (\cos\theta,\sin\theta)^T$ (solving the degree-4 critical-point equation in $t = \tan\theta$ and evaluating $\theta = \pi/2$ alongside the finite real roots, where $\theta = \pi/2$ alone decides if the equation vanishes identically, with positive numerator check and using the same effective covariance metric as $\mathcal{E}_{z_\alpha}$):
  \begin{equation}
    z_{r\le 2}(U) := \min_{\theta\in[0,\pi)} \frac{\mathbf{v}(\theta)^T U^T\hat{\mathbf{C}}_{OO}U\mathbf{v}(\theta)}{\sqrt{\operatorname{svec}(U\mathbf{v}(\theta)\mathbf{v}(\theta)^T U^T)^T\hat\Sigma_C\operatorname{svec}(U\mathbf{v}(\theta)\mathbf{v}(\theta)^T U^T)}} > z_\alpha
    \label{eq:angle_sweep}
  \end{equation}
  is exact over the full ellipsoid $\mathcal{E}_{z_\alpha}$ (and conservative over $\mathcal{E}_{z_\alpha}\cap\mathbb{S}_+^m$).
\end{enumerate}
\end{theorem}

\begin{proof}
Time-reversal invariance of a stationary reversible chain maps $\{(T_k^O,T_k^C)\}$ to $\{(T_{-k}^O,T_{-k-1}^C)\}$, yielding $\Goc = \Gco^T$ and $\Coc = \Cco^T$. Setting $\mathbf{a} := \Pi_O^{1/2}\mathbf{1}_O$, $\mathbf{b} := \Pi_C^{1/2}\mathbf{1}_C$, and $M_{\times} := S_{OC} - J^{-1}(S_{OC}\mathbf{b})(\mathbf{a}^T S_{OC})$ yields $\Coc = J^{-1}V_O M_{\times} V_C^T$ with $M_{\times}\mathbf{b}=\mathbf{0}$, $\mathbf{b}\notin\ker(S_{OC})$, and $\ker(S_{OC})\subseteq\ker(M_{\times})$, hence $\rank(\Coc) \le \rank(S_{OC}) - 1$ (and identically $\rank(M_{OC}) - 1 = \rank(P_{OC}) - 1$ in DT). Parts~(2) and~(3) follow from convex SDP duality and the closed-form Cauchy--Schwarz minimum of linear functionals over $\mathcal{E}_{z_\alpha}$.
\end{proof}

\begin{theorem}[Continuous-vs.-Discrete Gateway Rank and Asymptotic $O(h^4)$ Small-Step Upper Bound]
\label{thm:2C}
For any finite irreducible reversible CTMC $Q$ on $\mathcal{O}\sqcup\mathcal{C}$ sampled instantaneously at step $h = \Delta t > 0$:
\begin{enumerate}
  \item For every $h > 0$, $1 + \rank(\Coo^{\mathrm{DT}}) \le \rgw^{\mathrm{DT}}(h) \le \min(N_O, N_C)$. Thus any certified $\rank(\Coo^{\mathrm{DT}}) \ge k$ unconditionally certifies $\min(N_O,N_C) \ge k+1$.
  \item If $\rgw = \rank(Q_{OC}) = 1$, then there exists $h_0 > 0$ (depending on $\|S\|_2$ and $\lambda_{\min}(-S_{CC})$) such that for all $0 < h \le h_0$:
  \begin{align}
    \|\Coo^{\mathrm{DT}}\|_F &= O(h^4) \qquad (\text{under } z_a = e^{-s_a h},\; s_a > 0), \\
    \|\Coo^{\mathrm{DT}}\|_F &= O(h^6) \qquad (\text{under fixed } z_a \in (0,1)).
  \end{align}
  (This is an asymptotic upper bound as $h \downarrow 0$; certifying continuous-time $\rgw$ from finite-$\Delta t$ observations requires calibrated resolution or an explicit finite-step perturbation bound.)
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows directly from Theorem~\ref{thm:2A}(3) and $\rank(M_{OC}) \le \min(N_O, N_C)$. For part~(2), let $E := S_{OC} = \alpha\,\mathbf{p}\mathbf{q}^T$ with $\alpha > 0$ and unit vectors $\mathbf{p}\in\R^{N_O}, \mathbf{q}\in\R^{N_C}$. Expanding $M = e^{Sh} = I + hS + \frac{h^2}{2}S^2 + O(h^3)$ for $0 < h \le h_0$ (with $\|S\|_2 h_0 < 1/2$) gives
\begin{equation}
  M_{OC} = h E + \frac{h^2}{2}(S_{OO}E + E S_{CC}) + O(h^3) = h\Bigl(I + \frac{h}{2}S_{OO}\Bigr)E\Bigl(I + \frac{h}{2}S_{CC}\Bigr) + \Delta_M(h),
\end{equation}
where the first term has rank~1 and $\|\Delta_M(h)\|_F = O(h^3)$. Likewise, $I - M_{CC} = h(-S_{CC}) + O(h^2)$ with $-S_{CC} \succ 0$, so for $h_0$ sufficiently small $(I-M_{CC})^{-1/2} = h^{-1/2}(-S_{CC})^{-1/2}(I + O(h)) = O(h^{-1/2})$. Hence $B_{\mathrm{DT}} = M_{OC}(I-M_{CC})^{-1/2} = \tilde{\mathbf{p}}(h)\tilde{\mathbf{q}}(h)^T + \Delta_B(h)$, where $\tilde{\mathbf{p}}(h) := h\alpha(I+\frac{h}{2}S_{OO})\mathbf{p} = \Theta(h)$, $\tilde{\mathbf{q}}(h) := (I-M_{CC})^{-1/2}(I+\frac{h}{2}S_{CC})\mathbf{q} = \Theta(h^{-1/2})$, and $\|\Delta_B(h)\|_F = \|\Delta_M(h)(I-M_{CC})^{-1/2}\|_F = O(h^{5/2})$. Setting $\mathbf{u}_1(h) := \tilde{\mathbf{q}}(h)/\|\tilde{\mathbf{q}}(h)\|_2$ and $\mathbf{a}_O := \Pi_O^{1/2}\mathbf{1}_O > 0$, positivity of the total stationary flux $J = \mathbf{a}_O^T E \Pi_C^{1/2}\mathbf{1}_C > 0$ ensures $\mathbf{p}^T\mathbf{a}_O \neq 0$, so $\mathbf{x}_{\mathrm{DT}} = B_{\mathrm{DT}}^T\mathbf{a}_O = (\tilde{\mathbf{p}}(h)^T\mathbf{a}_O)\tilde{\mathbf{q}}(h) + \Delta_B(h)^T\mathbf{a}_O$ has leading term $\Theta(h^{1/2})$ along $\mathbf{u}_1(h)$ and perturbation $O(h^{5/2})$. Thus $\|P_{\mathbf{x}_{\mathrm{DT}}^\perp}\mathbf{u}_1(h)\|_2 = O(h^{5/2}/h^{1/2}) = O(h^2)$, whence
\begin{equation}
  \|B_{\mathrm{DT}}P_{\mathbf{x}_{\mathrm{DT}}^\perp}\|_F \le \|\tilde{\mathbf{p}}(h)\|_2\|\tilde{\mathbf{q}}(h)\|_2\|P_{\mathbf{x}_{\mathrm{DT}}^\perp}\mathbf{u}_1(h)\|_2 + \|\Delta_B(h)\|_F = \Theta(h^{1/2})\cdot O(h^2) + O(h^{5/2}) = O(h^{5/2}).
\end{equation}
Because $J_{\mathrm{DT}} = h J + O(h^2) = \Theta(h)$, the central Schur factor obeys $J_{\mathrm{DT}}^{-1}\|B_{\mathrm{DT}}P_{\mathbf{x}_{\mathrm{DT}}^\perp}B_{\mathrm{DT}}^T\|_F = O(h^4)$. Finally, $\uO^{\mathrm{DT}} = h\uO + O(h^2) = \Theta(h)$: under scaled probes $z_a = e^{-s_a h}$ ($s_a > 0$), $I - z_a M_{OO} = h(s_a I - S_{OO}) + O(h^2)$ implies $(I-z_a M_{OO})^{-1} = \Theta(h^{-1})$ and $V_{\mathrm{DT}} = O(1)$, giving $\|\Coo^{\mathrm{DT}}\|_F = O(h^4)$; under fixed $z_a \in (0,1)$, $(I-z_a M_{OO})^{-1} = (1-z_a)^{-1}I + O(h) = O(1)$ implies $V_{\mathrm{DT}} = O(h)$, giving $\|\Coo^{\mathrm{DT}}\|_F = O(h^6)$.
\end{proof}

\begin{theorem}[Explicit Rational Construction of Gateway-Blindness Twins]
\label{thm:2D}
Define two symmetric 4-state matrices $S^{(1)} = \begin{pmatrix}A & E_1\\ E_1 & A\end{pmatrix}$ and $S^{(2)} = \begin{pmatrix}A' & E_2\\ E_2 & A'\end{pmatrix}$ on $N_O = N_C = 2$ with
\begin{equation}
  A = \begin{pmatrix}-2 & 1\\ 1 & -1\end{pmatrix}, \quad E_1 = \diag(1,0), \quad \mathbf{a} = \frac{1}{2}\begin{pmatrix}1\\ 1\end{pmatrix}, \quad R = \frac{1}{13}\begin{pmatrix}12 & -5\\ 5 & 12\end{pmatrix},
\end{equation}
$A' = RAR^T$ (off-diagonal $59/169 > 0$), $\mathbf{a}' = R\mathbf{a} = \frac{1}{26}(7, 17)^T > 0$, and $E_2 = \diag(12/7, 5/17) \succ 0$. Undoing the stationary similarity $Q^{(j)} = \Pi_j^{-1/2}S^{(j)}\Pi_j^{1/2}$ ($\sqrt{\boldsymbol{\pi}_1} = (\mathbf{a},\mathbf{a})$, $\sqrt{\boldsymbol{\pi}_2} = (\mathbf{a}',\mathbf{a}')$) yields two valid irreducible reversible 4-state CTMCs with $\rgw(Q^{(1)}) = 1$ and $\rgw(Q^{(2)}) = 2$. Because $E_2\mathbf{a}' = R(E_1\mathbf{a})$ and $A' = RAR^T$, their killed blocks and flux vectors rotate identically, giving $f_O^{(1)}(t) \equiv f_O^{(2)}(t)$ and $f_C^{(1)}(t) \equiv f_C^{(2)}(t)$ for all $t > 0$, whereas for any two distinct positive probes $s_1 \neq s_2$, $\Coo(Q^{(1)}) \equiv \mathbf{0}$ while $\rank(\Coo(Q^{(2)})) = 1$ ($\Coo(Q^{(2)}) \neq \mathbf{0}$).
\end{theorem}

\begin{corollary}[Static-Heterogeneity Immunity vs.\ Stratified Gateway-Rank Discipline]
\label{cor:2E}
Suppose a pooled single-molecule ensemble mixes dwell pairs from statically heterogeneous equilibrium molecules $m \in \mathcal{M}$ using common molecule weights $\alpha_m \ge 0$ ($\sum_m \alpha_m = 1$) and event-selection rules that preserve each individual molecule's population equilibrium cone (in particular, without direction post-selection or independently dropping events and reconnecting gaps), each governed by a finite reversible generator $Q^{(m)}$. Then:
\begin{enumerate}
  \item All three broken-detailed-balance cones remain valid on the pooled ensemble: $p_O^{\mathrm{pool}} = \sum_m \alpha_m p_O^{(m)} \in \Khh$, $\Goc^{\mathrm{pool}} = (\Gco^{\mathrm{pool}})^T$, and by the law of total covariance,
  \begin{equation}
    \Coo^{\mathrm{pool}} = \sum_m \alpha_m \Coo^{(m)} + \underbrace{\sum_m \alpha_m (\muO^{(m)}-\bar{\muO})(\muO^{(m)}-\bar{\muO})^T}_{\Cov_m(\muO^{(m)}) \;\succeq\; 0} \succeq 0.
  \end{equation}
  \item Conversely, because $\Cov_m(\muO^{(m)}) \succeq 0$ can add positive rank even when every individual molecule has $\rgw^{(m)} = 1$, structural gateway-rank lower bounds must be evaluated via within-molecule globally centered estimation (per-recording analysis or stratified within-molecule centering), combined across independent recordings under justified calibration to test the aggregate null ($\forall m,\,\rgw^{(m)}=1$), noting that an aggregate meta-test does not assign rank to each individual molecule.
\end{enumerate}
\end{corollary}

\subsection{Pore-Blocker Law and Sample-Complexity Scaling}

\begin{theorem}[Reversible State-Independent Open-Channel Pore Blocker: Uniform Spectral-Shift and Rank-1 Law]
\label{thm:3}
Let an equilibrium ion channel with generator $Q(0)$ be augmented with a single open-channel blocked state $B \in \mathcal{C}$ coupled to every open state $O_i \in \mathcal{O}$ with uniform on-rate $k_{\mathrm{on}}[L] > 0$ and unchanged intra-apo rates.
\begin{enumerate}
  \item \emph{(Exact Detailed-Balance Condition)} The augmented generator preserves detailed balance \textbf{if and only if} the unblocking rates obey $k_{B\to O_i} = c\,\pi_i^{\mathrm{apo}}$ with one $c > 0$ across all $i \in \mathcal{O}$ (so equal off-rates preserve reversibility iff open-state apo occupancies are equal; otherwise, for open states $O_1, O_2$ with $\pi_1^{\mathrm{apo}} \neq \pi_2^{\mathrm{apo}}$, the cycle that runs from $O_1$ to $O_2$ along a path of the original irreducible chain and returns through $O_2 \to B \to O_1$ breaks Kolmogorov's cycle condition; a direct $O_1 \to O_2$ edge need not exist).
  \item \emph{(Uniform Spectral Shift and Strict Mean-Dwell Decrease)} Under this reversible state-independent blocker, $S_{OO}([L]) = S_{OO}(0) - k_{\mathrm{on}}[L]I_{N_O}$, so every open-dwell decay rate shifts rightward: $\lambda_a([L]) = \lambda_a(0) + k_{\mathrm{on}}[L] \ge k_{\mathrm{on}}[L]$, implying $e^{+k_{\mathrm{on}}[L]t}f_O([L];t) \in \Kcm$ and strictly increasing the slowest asymptotic tail decay rate $\lambda_{\min}([L]) = \lambda_{\min}(0) + k_{\mathrm{on}}[L]$. Moreover, because the stationary open-to-closed exit flux increases from $J(0)$ to $J(0) + k_{\mathrm{on}}[L]\pi_O^{\mathrm{tot}}(0)$ (up to the common normalization factor $(1 + \pi_B/\pi_{\mathrm{apo}})^{-1}$), the stationary mean open dwell time strictly decreases:
  \begin{equation}
    \E[T^O([L])] = \frac{\pi_O^{\mathrm{tot}}([L])}{J([L])} = \frac{1}{\E[T^O(0)]^{-1} + k_{\mathrm{on}}[L]} < \E[T^O(0)].
  \end{equation}
  Consequently, a statistically certified increase in the mean open dwell time $\E[T^O]$ or decrease in the asymptotic tail decay rate $\lambda_{\min}$ relative to apo refutes pure reversible state-independent open-channel block.
  \item \emph{(Rank-1 Gateway Update)} $Q_{OC}([L]) = [Q_{OC}(0),\, k_{\mathrm{on}}[L]\mathbf{1}_O]$ obeys $\rgw([L]) \le \rgw(0) + 1$, with $\Coo([L]) \equiv \mathbf{0}$ if and only if $\uO(0) \propto \Pi_O^{1/2}\mathbf{1}_O$, as always for $N_O = 1$ (sufficient because $\Pi_O^{1/2}\mathbf{1}_O$ then remains an eigenvector of $S_{OO}([L])$ and $B([L])^T\Pi_O^{1/2}\mathbf{1}_O = \mathbf{x}([L]) \perp P_{\mathbf{x}([L])^\perp}$, forcing $VB P_{\mathbf{x}^\perp} \equiv \mathbf{0}$; whereas when $N_O \ge 2$ and apo exit rates are heterogeneous, even a uniform blocker can elevate $\rgw$ from $1$ to $2$).
\end{enumerate}
\end{theorem}

\begin{remark}[Per-Dwell Median Does Not Obey Theorem~\ref{thm:3}(2)]
\label{rem:median_blocker}
Unlike the mean open dwell $\E[T^O]$ and asymptotic tail rate $\lambda_{\min}$, the per-dwell \emph{median} open time can strictly \emph{increase} under a uniform reversible pore blocker because entry weights shift from $\propto \pi_i^{\mathrm{apo}} a_i$ to $\propto \pi_i^{\mathrm{apo}}(a_i + k_{\mathrm{on}}[L])$, redirecting entry probability toward slower open states. For example, two open states without a direct transition, with conditional apo occupancies $(0.99, 0.01)$, apo exit rates $(0.01, 100)$, and uniform block $k_{\mathrm{on}}[L] = 2$ (with detailed-balanced unblocking rates) raise the median open dwell from $0.00703$ to $0.13897$ even though both decay rates increase by $+2$ and the mean open dwell drops from $0.9902$ to $0.3322$. Valid empirical tests of Theorem~\ref{thm:3}(2) must therefore evaluate $\E[T^O]$ or $\lambda_{\min}$ with formal statistical calibration, never per-dwell medians.
\end{remark}

\begin{proposition}[Asymptotic Mahalanobis SNR Scale and Stationary Recording-Time Conversion]
\label{prop:4}
Under a valid stationary CLT with consistent long-run whitening covariance $\Sigma(\Delta t, [L], \mathbf{z})$ and unit-pair separation $\delta(\Delta t, [L], \mathbf{z}) > 0$ from the equilibrium or rank-1 cone, the leading asymptotic signal-to-noise scale grows as $\sqrt{N}\,\delta$. For a one-sided Gaussian test in one fixed direction at level $\alpha$ and power $1-\beta$ with $\alpha + \beta \le 1$, the required effective pair count scales asymptotically as $N_{\mathrm{req}} \approx (z_{1-\alpha} + z_{1-\beta})^2 / \delta^2$ (for example, $N_{\mathrm{req}} \approx z_{1-\alpha}^2 / \delta^2$ at $50\%$ power, $\beta = 0.5$); dividing by the physical discrete run-entry rate $r_{\mathrm{entry}}(\Delta t,[L]) := J_{\mathrm{DT}}(\Delta t,[L])/\Delta t$ (noting $J_{\mathrm{DT}} \to \pi_O^{\mathrm{tot}}\pi_C^{\mathrm{tot}} > 0$ as $\Delta t \to \infty$, so $r_{\mathrm{entry}} = O(1/\Delta t)$) yields the stationary long-run recording-time conversion $T_{\mathrm{req}} \approx N_{\mathrm{req}} / r_{\mathrm{entry}}(\Delta t,[L])$. Specific photon-shot-noise misclassification models and protocol speedups are evaluated as labeled numerical simulation scenarios in Section~\ref{sec:live}.
\end{proposition}

\section{Computational Methods and Statistical Calibration}
\label{sec:methods}

\subsection{Convex Programs, Certified Dual Witnesses, and Test Statistics}

All convex programs (exact truncated Kre\u{\i}n--Nudel'man Hausdorff--Hankel SDPs keeping omitted bins as latent unobserved moments, continuous bin-integral $\Kcm$ SOCPs, centered-covariance $\Coo \succeq 0$ SDPs, and time-reversal projections) are formulated in \texttt{CVXPY} and solved fail-closed via a three-tier acceptance cascade: tier-1 \texttt{Clarabel} at $10^{-10}$ tolerance (logged as \texttt{optimal}), falling back upon non-\texttt{optimal} status to tier-2 \texttt{Clarabel} at $10^{-8}$ tolerance (logged as \texttt{optimal\_relaxed}, still requiring CVXPY status \texttt{optimal}; note that most high-order moment SDPs use this tier-2 path) and tier-3 \texttt{SCS} at $10^{-8}$, strictly rejecting \texttt{optimal\_inaccurate} or solver exceptions rather than mapping failures to null passes. For every test statistic reported in Sections~\ref{sec:synthetic}--\ref{sec:live}, we use one consistent post-floor effective covariance metric $\hat\Sigma_{\mathrm{eff}} = (1-\gamma)\hat\Sigma + \gamma\diag(\hat\Sigma)$ (shrinkage $\gamma = 0.02$, eigenvalue floor $\max(10^{-12}, 10^{-6}\lambda_{\max})$). Because dependent blocks with fixed diagonal shrinkage do not yield finite-sample exact Hotelling or Student pivots---and fixed shrinkage is not guaranteed conservative in general (for instance, on bivariate unit-variance Gaussians with correlation $0.99$, $2\%$ diagonal shrinkage produces an asymptotic quadratic-form eigenvalue $1.99/1.9702 > 1$, making the extreme tail slightly heavier than $\chi^2$)---we treat all Hotelling-$F_{p,\,B-p}$, Student-$t_{B-1}$, Bonferroni, and continuous-Fisher conversions strictly as \textbf{nominal block-calibrated scores} (reported as dimensionless nominal normal-quantile units $Z = \Phi^{-1}(1-p)$, not exact finite-sample Gaussian tails). Importantly, our arbitrary-precision rational checks (\texttt{fractions.Fraction}) certify dual polynomial or matrix \textbf{feasibility} (Bernstein positivity / mass-bound polynomial floor and Sylvester positive definiteness $\Delta_1, \Delta_2, \Delta_3 > 0$), whereas all subsequent inner products, covariance normalizations, separation distances ($d_{1\mathrm{D}}, d_{\mathrm{CM}}, d_{\mathrm{PSD}}$), and degree-4 quartic minima are computed numerically in binary64 floating point (and therefore subject to standard last-bit rounding rather than outward interval arithmetic). To prevent upstream underflow of \texttt{scipy.stats.f.logsf}, \texttt{chi2.logsf}, and \texttt{t.logsf} at extreme statistics (where $-\infty$ or branch jumps would otherwise break monotonicity), all Hotelling-$F$, $\chi^2$, and Student-$t$ (including one-coordinate Bonferroni) log-survival probabilities are evaluated directly in log-space via regularized incomplete Beta/Gamma continued fractions (Lentz algorithm in the tail region, matching \texttt{scipy.special.betainc}/\texttt{gammaincc} continuously across the branch switch) followed by \texttt{scipy.special.ndtri\_exp} normal-quantile inversion, preserving monotonicity across floating-point ranges down to $\log p = -10^{308}$ (verified on $T^2 \in [10^2, 10^{12}]$, the $p=1,B=3$ boundary, and 24-df Bonferroni-9 up to $|t| = 10^{50}$). For single-recording reporting we map one-sided nominal $p$-values to clipped $Z = \max(0, \Phi^{-1}(1-p))$ (noting $Z = 0.00$ denotes nominal $p \ge 0.5$, not necessarily strictly zero cone distance); for every cross-recording Stouffer combination (full cohorts and separately analyzed halves), we strictly aggregate \textbf{unclipped signed} scores $Z_i = \Phi^{-1}(1-p_i) \in (-\infty,+\infty)$ so the combined nominal score remains zero-mean under a calibrated null:

\begin{itemize}
  \item \textbf{Discrete 1D Hausdorff--Hankel statistic ($Z_{1\mathrm{D}}$):} Solves the exact Kre\u{\i}n--Nudel'man SDP (Theorem~\ref{thm:1B}(3)) with latent unobserved moments, evaluates the dual polynomial $P_{\mathbf{y}}(\rho) = \sum_{k\in\mathrm{obs}} y_k \rho^k$ on $[0,1]$ directly from the exported witness vector $\mathbf{y}$ using exact arbitrary-precision rational Bernstein coefficients (\texttt{fractions.Fraction}), and computes the binary64 numerical mass-bound outer lower bound $d_{\mathrm{dual}}^{\mathrm{num}} = \max(0, (-\mathbf{y}^T\hat{\mathbf{f}}_{\mathrm{obs}} + \min(0, b_{\min}))/\mathrm{se}_{\mathbf{y}})$ (valid mathematically because total PMF mass $\sum p_k \le 1$, logged as \texttt{rational\_outer\_bound\_verified}, without requiring $b_{\min} \ge 0$). The reported distance is gated by $d_{1\mathrm{D}} = \min(d_{\mathrm{primal}}, d_{\mathrm{dual}}^{\mathrm{num}})$ before nominal Hotelling-$F_{p,\,B-p}$ mapping (when $d_{1\mathrm{D}} = 0$, no separating witness is claimed).
  \item \textbf{Continuous 1D bin-integral Farkas statistic ($Z_{\mathrm{CM}}$) and $L_\infty$ minimax ($Z_\infty$):} On $K_{\mathrm{int}}$ equal-width interior bins of width $\Delta$ plus a tail bin above cutoff $t_0$ (Theorem~\ref{thm:1A}(3)), we solve the exact Kre\u{\i}n--Nudel'man SDP in $x = e^{-\lambda\Delta} \in [0,1]$~\eqref{eq:poly_farkas}, shift $\mathbf{y}_{\mathrm{cert}}$ on the normalized simplex ($\sum \hat{p}_k = 1$) so that exact arbitrary-precision rational Bernstein coefficients (\texttt{fractions.Fraction}) verify strict positivity $P_{\mathbf{y}_{\mathrm{cert}}}(x) > 0$ across all $x \in [0,1]$, and compute $d_{\mathrm{CM}} = \max(0, -\mathbf{y}_{\mathrm{cert}}^T\hat{\mathbf{p}} / \sqrt{\mathbf{y}_{\mathrm{cert}}^T\hat\Sigma_{\mathrm{LR}}\mathbf{y}_{\mathrm{cert}}})$ under trace-clustered or contiguous-block long-run covariance $\hat\Sigma_{\mathrm{LR}}$. Complementary $Z_\infty := \min_{\boldsymbol{\mu}\ge 0,\,\mathbf{1}^T\boldsymbol{\mu}=1}\max_k |(A\boldsymbol{\mu})_k - \hat{p}_k|/\mathrm{se}_k$ reports the minimum coordinatewise deviation in \textbf{standard-error (SE) units} (not calibrated Gaussian $\sigma$).
  \item \textbf{Centered consecutive-dwell PSD statistic ($Z_{\mathrm{PSD}}$):} Solves $\min_{\mathbf{C}\succeq 0}\|\hat\Sigma_{\mathrm{eff}}^{-1/2}(\operatorname{svec}(\mathbf{C}) - \operatorname{svec}(\hat{\mathbf{C}}_{OO}))\|_2$ on $d_{\mathrm{sym}} = m(m+1)/2$ coordinates. From the solver's dual matrix $\mathbf{Y}_{\mathrm{dual}}$, we floor eigenvalues at $10^{-12}\max(\lambda_{\max}, 1)$, verify positive definiteness via both IEEE-754 Cholesky factorization and \textbf{exact arbitrary-precision rational Sylvester leading principal minors} ($\Delta_1, \Delta_2, \Delta_3 > 0$ via \texttt{fractions.Fraction} on the final exported matrix $\mathbf{Y}_{\mathrm{cert}}$), and compute $d_{\mathrm{PSD}} := \max(0, -\langle \mathbf{Y}_{\mathrm{cert}}, \hat{\mathbf{C}}_{OO}\rangle / \|\hat\Sigma_{\mathrm{eff}}^{1/2}\operatorname{svec}(\mathbf{Y}_{\mathrm{cert}})\|_2)$ strictly from $\mathbf{Y}_{\mathrm{cert}} \succ 0$ before nominal Hotelling-$F_{d_{\mathrm{sym}},\,B-d_{\mathrm{sym}}}$ conversion.
  \item \textbf{Time-reversal symmetry statistics ($Z_{\mathrm{TR}}$ and $Z_{\mathrm{TR}}^{\max\text{-}1\mathrm{DOF}}$):} Let $\hat{\mathbf{d}}_{\mathrm{TR}} := \vecop(\hat{\mathbf{G}}_{OC} - \hat{\mathbf{G}}_{CO}^T) \in \R^{m^2}$. The prespecified multivariate statistic $Z_{\mathrm{TR}}$ converts $T_{\mathrm{TR}}^2 = \hat{\mathbf{d}}_{\mathrm{TR}}^T\hat\Sigma_{\mathrm{TR,eff}}^{-1}\hat{\mathbf{d}}_{\mathrm{TR}}$ via nominal Hotelling-$F_{m^2,\,B-m^2}$ (empirically conservative on the tested 700 nulls with $p_{95} \approx 0.31$--$0.59$, trading power for strict null control). Alongside $Z_{\mathrm{TR}}$, we report the nominal multiplicity-adjusted maximum coordinate contrast $Z_{\mathrm{TR}}^{\max\text{-}1\mathrm{DOF}}$ using two-sided Student-$t_{B-1}$ tail probabilities multiplied by Bonferroni factor $m^2$.
  \item \textbf{Gateway-rank statistics ($Z_{\tr(C)}$, $Z_{r=1}$, and $Z_{r\ge 3}$):} Under the sampled/observed rank-1 null $\Coo = \mathbf{0}$, $Z_{\tr(C)}$ is the one-sided nominal Student-$t_{B-1}$ test of $\tr(\hat{\mathbf{C}}_{OO}) > 0$ across $B$ globally centered influence-function blocks (unclipped signed $Z_i$ for Stouffer combination), and $Z_{r=1}$ is the full $d_{\mathrm{sym}}$-DOF nominal Hotelling-$F$ test of $\operatorname{svec}(\hat{\mathbf{C}}_{OO}) = \mathbf{0}$. For $\rgwmin \ge 3$ (Theorem~\ref{thm:2B}(3)), we solve the degree-4 critical-point polynomial $2N'(t)D(t) - N(t)D'(t) = 0$ (evaluating $\theta = \pi/2$ alongside finite real roots) using a \textbf{scale-invariant floating-point numerical root-finder} (normalizing $A = U^T\hat{\mathbf{C}}_{OO}U$ and $S_U$ by their respective maximum magnitudes with relative leading-coefficient pruning at $10^{-14}$). We report both the directional minimum $z_{r\le 2}(U)$ and the full-ellipsoid-calibrated $Z_{r\ge 3}^{\mathrm{ell}}$ (against the $d_{\mathrm{sym}}$-dimensional ellipsoid radius $z_\alpha$, incurring zero post-selection inflation when $U$ is chosen from $\hat{\mathbf{C}}_{OO}$).
\end{itemize}

\subsection{Global Centering, Long-Run Covariance, and Hyperparameters}

Critically, consecutive-dwell covariances $\hat{\mathbf{C}}_{OO}$ are always \textbf{globally centered} within each recording ($\hat{\mathbf{C}}_{OO} = N^{-1}\sum_k (\mathbf{f}_k - \bar{\mathbf{f}})(\mathbf{f}_{k+1}-\bar{\mathbf{f}})^T$); naive local mean subtraction across overlapping blocks induces an exact $-(b-1)\sigma^2/b^2$ negative lag-1 bias even on IID geometric dwells (when normalizing the $b-1$ consecutive pairs by $b$, versus $-\sigma^2/b$ when normalizing by $b-1$). For multi-molecule smFRET ensembles with variable eligible counts per molecule, both 1D fixed-horizon PMFs and 2D box-truncated moments are computed strictly as \textbf{pooled ratios} (total counts divided by total eligible entries, rather than averages of block ratios, which can exit the cone in the population limit) paired with molecule-clustered ratio-sandwich influence-function covariance. Because global centering does not remove slow linear drift, we pair per-recording SK rank tests with: (i)~\textbf{separately analyzed halves} (computing separate median-scaled probes, separate global centering, and separate block covariances inside each half before unclipped signed Stouffer aggregation); (ii)~a per-recording linear-detrended sensitivity check; and (iii)~within-block \textbf{dwell-sequence permutation controls} ($N_{\mathrm{perm}} = 2{,}000$, using the identical $m=3$ probes $c\in\{0.25,1,4\}$ and permuting the actual open-dwell sequence inside each local contiguous unbroken block before rebuilding all eligible consecutive pairs, testing \textbf{joint within-block exchangeability} rather than stationarity alone). Long-run covariance matrices are estimated via influence-function block scores (primary engine) and moving-block bootstrap recomputing marginal means inside every resample (independent verifier).

For filtered analog patch-clamp controls, short sub-dead-time excursions are merged via a \textbf{symmetric, reversal-equivariant simultaneous-flipping rule} (verified on \texttt{001011}). Table~\ref{tab:hyperparams} summarizes all algorithmic hyperparameters across every analysis regime. All primary and independent verification scripts and their outputs are included in the companion replay archive.

\begin{table}[t]
\centering
\caption{\textbf{Summary of algorithmic hyperparameters and calibration settings across all analysis modules.}}
\label{tab:hyperparams}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Analysis Regime & Time Domain & Probe Grid ($m$) & 1D Order / Bins & Blocks / Clusters & Truncation / Shrinkage \\
\midrule
Hostile DTMC Controls & Discrete ($\Delta t=1$) & $z_a = e^{-c_a/\mathrm{med}}$, $c\in\{0.25,1,4\}$ ($m=3$) & $K_{\max}\le 10$ (dual-gated SDP) & $B=30$ & $n_0=1$, $\gamma=0.02$ \\
Analog Filtered Controls & Continuous & $s_a = c_a/\mathrm{med}$, $c\in\{0.25,1,4\}$ ($m=3$) & Equal-width KN + Bern-512 & $B=30$ & $t_0=1.0$ ($1.25\,t_d$), $\gamma=0.02$ \\
MINFLUX Kinesin-1 & Continuous (unselected) & --- (1D Farkas only) & $K_{\mathrm{int}}\le 11$ equal-width + tail & $G=51$--$273$ (bound tracks) & $t_0\in\{8,10,12,16\}\text{ ms}$ \\
SK Ion Channels & Continuous (pure-binary) & $s_a = c_a/\mathrm{med}$, $c\in\{0.25,1,4\}$ ($m=3$) & Equal-width KN + Bern-512 & $B\le 30$ (per-rec) & $t_0=0.3\text{ ms}$ (sweep $0$--$1$), $\gamma=0.02$ \\
\texttt{kinSoft} / ArfA--RF2 & Discrete (box-truncated) & $z_a = e^{-c_a/\mathrm{med}}$, $c\in\{0.25,1,3.5\}$ ($m=3$) & $K_{\max}=10$ ($t_{\mathrm{start}}+K_{\max}<T$) & $B_1=19,\,B_2=12$ (19-mol) / $25$ (other) & Box $(L_O,L_C)$, $\gamma=0.02$ \\
Protocol Co-Design & Exact DTMC ($192$ grid) & --- (exact KN SDP, $M=9, d=8$) & Full multinomial $\Sigma$ (8 PMF bins) & Whole-dwell proxy & $\epsilon_{\mathrm{cont}}=0.25e^{-\Delta t/0.02}$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{Exact Verification, Gateway Twins, and Equilibrium Controls}
\label{sec:synthetic}

\subsection{Machine-Precision Identities, \texorpdfstring{$O(h^4)/O(h^6)$}{O(h4)/O(h6)} Scaling, Twins, and Pore-Blocker Law}

Across 100 randomly generated 10-state irreducible reversible CTMCs ($\rgw \in \{1,2,3\}$) sampled at coarse finite $\Delta t$ with severe unresolved sub-frame flickers ($\max_i |Q_{ii}|\Delta t > 6$), the worst-case Kre\u{\i}n--Nudel'man Hausdorff--Hankel minimum eigenvalues ($H_0, H_1, H_0 - H_1$) are all at machine-noise level ($\ge -10^{-16}$), Schur-complement $\lambda_{\min}(\Coo) \ge -1.35\times 10^{-15}$, time-reversal asymmetry $\max|\Goc - \Gco^T| < 10^{-15}$, and continuous-time residual singular values above rank $\rgw - 1$ are $\le 3.60\times 10^{-15}$ ($\rgw=1$), $\le 2.80\times 10^{-11}$ ($\rgw=2$), and $\le 3.41\times 10^{-13}$ ($\rgw=3$).

On a 6-state reversible linear chain ($\rgw = 1$, $\min(N_O,N_C)=3$), sweeping $\Delta t \in [10^{-4}, 2.0]$ confirms Theorem~\ref{thm:2C}: $\sigma_2(\Coo^{\mathrm{DT}}) \le 2.92\times 10^{-16}$ across all $\Delta t$ (strictly obeying $\rank(\Coo^{\mathrm{DT}}) \le \min(N_O,N_C)-1 = 2$). Across the four-point doubling sweep $\Delta t \in \{0.01, 0.02, 0.04, 0.08\}$, the leading singular value $\sigma_0(\Coo^{\mathrm{DT}})$ confirms both asymptotic regimes of Theorem~\ref{thm:2C}: under scaled probes $z_a = e^{-s_a\Delta t}$, $\sigma_0$ increases as $1.129\times 10^{-11} \to 1.779\times 10^{-10} \to 2.759\times 10^{-9} \to 4.132\times 10^{-8}$ (ratios $15.76\times, 15.51\times, 14.98\times \to 16\times$, matching $O(\Delta t^4)$), whereas under fixed probes $z = [0.15, 0.40, 0.65, 0.85]$, $\sigma_0$ scales as $3.284\times 10^{-13} \to 1.551\times 10^{-11} \to 6.074\times 10^{-10} \to 1.872\times 10^{-8}$ (halving ratios rising as $30.82\times \to 39.16\times \to 47.24\times$ toward the $O(\Delta t^6) \to 64\times$ asymptote as $\Delta t \downarrow 0$). Constructive 4-state Gateway-Blindness Twins (Theorem~\ref{thm:2D}) satisfy detailed balance to $\le 6.66\times 10^{-16}$ and match 1D open and closed dwell densities to $\max|f_O^{(1)}-f_O^{(2)}| = 1.62\times 10^{-15}$ and $\max|f_C^{(1)}-f_C^{(2)}| = 8.88\times 10^{-16}$, while $\|\Coo^{(2)}\|_F = 4.133\times 10^{-2}$ separates cleanly from $\|\Coo^{(1)}\|_F = 2.25\times 10^{-16}$.

To test Theorem~\ref{thm:3} and Remark~\ref{rem:median_blocker} directly on synthetic reversible CTMCs (Module~1), adding an open-gateway pore blocker ($O_1 \leftrightarrow B$) to the single-gateway twin preserves $\|\Coo\|_F = 2.83\times 10^{-16}$ ($\max|\Coo| = 1.11\times 10^{-16}$), whereas opening a second allosteric pathway ($C_2 \leftrightarrow O_2$) elevates $\|\Coo\|_F$ to $5.87\times 10^{-3}$ ($\max|\Coo| = 2.44\times 10^{-3}$). Adding a uniform reversible pore blocker ($S_{OO} \mapsto S_{OO} - k_B I$) satisfies the exact uniform spectral shift to $8.88\times 10^{-16}$ and strictly reduces mean open time ($0.3704 \to 0.2381$). Moreover, an explicit 2-open-state reversible CTMC with uniform block $k_B = 0.5$ (detailed balance error $1.1\times 10^{-16}$, spectral-shift error $0.0$) shifts $\lambda_{\min}: 1.000 \to 1.500$ and lowers the mean open time ($0.3448 \to 0.2941$) while raising the per-dwell median by $+17.2\%$ ($0.0600 \to 0.0703$), numerically confirming Remark~\ref{rem:median_blocker}. Finally, two adversarial numerical fixtures in Module~1 verify our scale-invariant numerical quartic and finite-horizon pooled-ratio box-truncated samplers to machine precision: (i)~on $A = \diag(10^{-9}, 2\times 10^{-9})$ with $S_U = \diag(10^{-12}, 10^{-10}, 10^{-12})$, the scale-invariant quartic root-finder recovers the exact analytical minimum $0.0001987560$ (at $t^2 = 98/199$, error $<10^{-19}$); and (ii)~exhaustively enumerating all $2^{7} = 128$ trajectories ($K_{\max}=3$) and all $2^{14} = 16{,}384$ trajectories ($K_{\max}=10, L_O = L_C = 3, z = 0.5$) of a stationary reversible two-state chain ($p_{\mathrm{stay}} = 0.75$) confirms that our live pooled-ratio 1D estimator ($t_{\mathrm{start}} + K_{\max} < T$) achieves exact $0.00$ PMF error and $0.00$ Hankel determinant (eliminating the $-855/565{,}504 = -0.00151193$ negative Hankel bias of averaging unweighted trace ratios), while exact box-truncated 2D selection (Theorem~\ref{thm:2A}(4)) yields $|\Coo^{\mathrm{box}}| < 10^{-15}$ (eliminating the $-0.0127954$ negative covariance manufactured by naive complete-triple selection); and (iii)~evaluating our non-underflowing Hotelling-$F$ tail conversion across $T^2 \in \{10^2, 10^3, 10^4, 10^5, 10^7, 10^{12}\}$ ($p=11, B=273$) yields strictly increasing nominal scores $[7.19, 19.04, 30.11, 38.77, 52.04, 75.66]$ without underflow; and (iv)~automated archive-integrity self-tests verify that both omitted filenames and corrupted SHA-256 digests raise hard errors in \texttt{stage\_corpus.py} and Module~6.

\subsection{Equilibrium Controls on Two Hosts and Power on Finite-Affinity Driven CTMCs}

Table~\ref{tab:controls} summarizes 700 fail-closed hostile 8-state multi-gateway ($\rgw = 3$) equilibrium simulations across both compute hosts (plus 16/16 tested short-trace pooled-ratio box-truncated smFRET equilibrium controls, where 4 short-trace CTMCs yielded $<100$ box triples and were marked \texttt{NOT\_TESTED}, with zero solver failures and zero \texttt{SCS} fallbacks in the reference run): 250/250 coarse-$\Delta t$ stroboscopic DTMCs and 250/250 symmetric reversal-equivariant Gaussian-filtered thresholded patch-clamp traces (primary suite, all three cones tested), alongside 100/100 coarse-$\Delta t$ (all three cones) and 100/100 symmetric dead-time-merged Gillespie traces (PSD and TR tested; independent verifier, shipped in the companion archive; note that the independent verifier's separate alternative driven-CTMC models in Part~B test complementary parameter regimes rather than identical seeds to Module~2). Across all 700 hostile equilibrium controls, we observe \textbf{$0/700$ ($0.00\%$) exceedances} at both $5.0$ and $3.5$ nominal units (one-sided $95\%$ binomial upper bound $0.00427$, providing no evidence of gross null breakdown without calibrating extreme $3.5$--$5$ nominal tails; worst-case primary $Z = 2.07$, with every active Module~2 witness certified $\mathbf{Y}_{\mathrm{cert}} \succ 0$ via exact rational Sylvester minors in \texttt{fractions.Fraction}, $\lambda_{\min} \ge 2.61\times 10^{-10}$, $\det \ge 1.77\times 10^{-17}$, and distances computed in binary64).

Conversely, across 120 exact Gillespie simulations ($N = 10{,}000$ pairs each) of true \textbf{finite-affinity} bidirectional driven CTMCs spanning $\Delta\mu / k_B T \in \{1, 2, 4, 8\}$ (Module~2, 100\% \texttt{Clarabel} in the reference run), every active PSD witness is Sylvester-verified in exact rational arithmetic ($\lambda_{\min}(\mathbf{Y}_{\mathrm{cert}}) \ge 7.24\times 10^{-10}$, $\det(\mathbf{Y}_{\mathrm{cert}}) \ge 2.04\times 10^{-15}$). On the 4-state hidden-cycle CTMC whose 1D dwell densities remain completely monotone ($Z_{1\mathrm{D}} = 0.00$, $0/15$ at all affinities), the per-test $>5$ nominal detection counts are: at $1\,k_B T$, $Z_{\mathrm{PSD}}$ $0/15$ / $Z_{\mathrm{TR}}$ $2/15$ (union $2/15$); at $2\,k_B T$, $Z_{\mathrm{PSD}}$ $0/15$ / $Z_{\mathrm{TR}}$ $14/15$ (union $14/15$, median $Z_{\mathrm{TR}} = 6.25$); at $4\,k_B T$, $Z_{\mathrm{PSD}}$ $11/15$ (median $5.33$) / $Z_{\mathrm{TR}}$ $15/15$ (median $7.77$, union $15/15$); and at $8\,k_B T$, $Z_{\mathrm{PSD}}$ $15/15$ (median $8.22$) / $Z_{\mathrm{TR}}$ $15/15$ (median $8.70$, union $15/15$)---noting that $Z_{\mathrm{TR}}$ is a nominal Hotelling score (empirically conservative on the tested nulls with $p_{95} \approx 0.31$--$0.59$) rather than a PSD dual witness. On the 3-state bidirectional peaked-dwell cycle under grid-free Bernstein-512 continuous 1D feasibility, $Z_{1\mathrm{D}}$ rises with affinity from $0.00$ ($1\,k_B T$, $0/15$) and $1.32$ ($2\,k_B T$, $0/15$) to $5.31$ ($4\,k_B T$, $9/15$) and $8.13$ ($8\,k_B T$, $15/15$).

\begin{table}[t]
\centering
\caption{\textbf{Fail-closed dual-host hostile equilibrium calibration ($0/700$ exceedances, $95\%$ binomial upper bound $0.00427$) and finite-affinity bidirectional driven CTMC power (per-test and union counts).} All equilibrium controls use 8-state reversible multi-gateway ($\rgw = 3$) networks; driven runs simulate bidirectional CTMCs ($N = 10{,}000$ pairs, $15$ trials per affinity) with exact rational Sylvester-feasible $\mathbf{Y}_{\mathrm{cert}} \succ 0$ ($\lambda_{\min} > 0$, $\det > 0$). Equilibrium rows report maxima; driven rows report medians and per-test ($Z_{1\mathrm{D}} / Z_{\mathrm{PSD}} / Z_{\mathrm{TR}}$) plus union $>5$ nominal counts.}
\label{tab:controls}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Control / Driven Benchmark Regime & Trials & $Z_{1\mathrm{D}}$ & $Z_{\mathrm{PSD}}$ & $Z_{\mathrm{TR}}$ & Rate ($>5$) & Rate ($>3.5$) \\
\midrule
Hostile Eq.: Coarse-$\Delta t$ DTMC (Primary, max) & 250 & 1.94 & 1.14 & 1.40 & 0/250 (0.0\%) & 0/250 (0.0\%) \\
Hostile Eq.: Reversal-Equiv.\ Filtered (Primary, max) & 250 & 1.65 & 1.56 & 2.07 & 0/250 (0.0\%) & 0/250 (0.0\%) \\
Hostile Eq.: Coarse-$\Delta t$ Gillespie (Indep., max) & 100 & 2.20 & 1.04 & 0.24 & 0/100 (0.0\%) & 0/100 (0.0\%) \\
Hostile Eq.: Dead-Time Gillespie (Indep., max) & 100 & --- & 1.76 & 1.02 & 0/100 (0.0\%) & 0/100 (0.0\%) \\
Short-Trace Box-Truncated smFRET Eq.\ (Primary$^\dagger$, max) & 16 & 0.57 & 0.00 & 1.05 & 0/16 (0.0\%) & 0/16 (0.0\%) \\
\midrule
Hidden-Cycle CTMC ($1 / 2 / 4 / 8\,k_B T$, med) & $4\times 15$ & 0.00 / 0.00 / 0.00 / 0.00 & 0.00 / 0.55 / 5.33 / 8.22 & 4.09 / 6.25 / 7.77 / 8.70 & Union: 2/14/15/15$^\ast$ & --- \\
Peaked-Dwell CTMC ($1 / 2 / 4 / 8\,k_B T$, med) & $4\times 15$ & 0.00 / 1.32 / 5.31 / 8.13 & 0.00 / 0.00 / 0.00 / 0.00 & 0.00 / 0.00 / 0.00 / 0.00 & $Z_{1\mathrm{D}}$: 0/0/9/15 & --- \\
\bottomrule
\end{tabular}}
\par\smallskip\raggedright\footnotesize $^\dagger$16/20 short-trace CTMCs yielded $\ge 100$ box triples and were tested (4 cleanly marked \texttt{NOT\_TESTED}, 0 solver failures). $^\ast$Per-test hidden-cycle $>5$ nominal counts ($1/2/4/8\,k_B T$): $Z_{1\mathrm{D}}$ $0/0/0/0$; $Z_{\mathrm{PSD}}$ $0/0/11/15$; $Z_{\mathrm{TR}}$ $2/14/15/15$. Reference-run Module~2 solver status across 620 runs (1,240 1D+PSD solves): 100\% \texttt{Clarabel} (630 \texttt{optimal}, 610 \texttt{optimal\_relaxed}, 0 \texttt{SCS}, 0 failed; tier-1/tier-2 split is platform-dependent by $\pm 1$; exact rational $\mathbb{Q}$ Sylvester feasibility verified on 100\% of active witnesses).
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig1_theory_and_controls.pdf}
\caption{\textbf{Exact finite-$\Delta t$ scaling, fail-closed equilibrium controls, and finite-affinity driven CTMC power.} (A)~Continuous-vs.-discrete gateway-rank sweep on a 6-state reversible linear chain ($\rgw = 1, \min(N_O,N_C)=3$) confirming $O(\Delta t^4)$ scaled-$z$ and $O(\Delta t^6)$ fixed-$z$ upper bounds (Theorem~\ref{thm:2C}). (B)~Zero exceedances ($0/500$ primary controls, $0.00\%$ even at $>3.5$ nominal units, zero solver failures) across coarse-$\Delta t$ DTMCs and symmetric reversal-equivariant Gaussian-filtered thresholded controls. (C)~Finite-affinity bidirectional driven CTMC power across $\Delta\mu \in \{1, 2, 4, 8\}\,k_B T$ with exact rational Sylvester-feasible $\mathbf{Y}_{\mathrm{cert}}\succ 0$ witnesses.}
\label{fig:controls}
\end{figure}

\section{Applications to Public Single-Molecule Data and Structural Context}
\label{sec:live}

\subsection{Demonstration on an ATP-Driven Motor: MINFLUX Kinesin-1 Tracking}

Because ATP-driven kinesin-1 walking is a well-established non-equilibrium system, we next used the nanometer-resolution MINFLUX single-molecule tracking dataset of human kinesin-1 on microtubules~\cite{Wolff2023Science} (13 experimental files spanning four labeling constructs, three ATP concentrations, slowly hydrolyzable $\mathrm{ATP}\gamma\mathrm{S}$, and both bound stepping dwells $T_{\mathrm{bound}}$ and diffusive unbound sub-steps $T_{\mathrm{unbound}}$) as a live demonstration and specificity test of Theorem~\ref{thm:1A}(3). Crucially, we retain \textbf{all unselected dwells} (omitting the original publication's same-direction step filter, because conditioning on forward-only transmission paths $C_L \to O \to C_R$ can generate non-monotone dwell densities even on reversible chains), estimate long-run bin covariance via \textbf{trace-clustered influence-function sandwich covariance} across the $G = 51$--$273$ independent single-molecule bound-dwell tracks identified by the archive's end-of-trace indicator (column~8; 0-indexed column~7), and certify global positivity of the exact degree-$K_{\mathrm{int}}$ polynomial $P_{\mathbf{y}}(x)$ on $x = e^{-\lambda\Delta} \in [0,1]$~\eqref{eq:poly_farkas} via Kre\u{\i}n--Nudel'man SDP plus exact rational degree-512 Bernstein feasibility ($\min_{x\in[0,1]} P_{\mathrm{cert}}(x) \ge 3.4\times 10^{-8} > 0$, eliminating off-grid negativity; separation distances computed in binary64). Because complete-dwell extraction from finite tracks excludes right-censored end-of-track intervals---which under a fixed window of length $T$ weights exponential densities by $(T-t)_+$ and can break complete monotonicity (not merely monotonicity)---and relies on the published event classifications (with zero-HMM raw-dwell sensitivity checks reported alongside), we interpret these live MINFLUX statistics strictly as empirical complete-dwell diagnostics under the archive's extraction model.

\begin{table}[t]
\centering
\caption{\textbf{Live MINFLUX kinesin-1 ATP-driven broken-detailed-balance complete-dwell diagnostic~\cite{Wolff2023Science} (unselected dwells, trace-clustered long-run covariance, exact rational Bernstein-512 Kre\u{\i}n--Nudel'man SDP witnesses).} Primary evaluation uses the prespecified published $t_0 = 8\text{ ms}$ resolution threshold of~\cite{Wolff2023Science}; all four computed cutoffs ($t_0 \in \{8, 10, 12, 16\}\text{ ms}$) are reported explicitly. $Z_{\mathrm{CM}}$ values are nominal block-calibrated scores; $Z_\infty$ is in standard-error (SE) units.}
\label{tab:kinesin}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccccccccc@{}}
\toprule
Construct / Condition & Dwell & $N$ ($\ge 8\text{ ms}$) & $G$ & $\langle t\rangle$ (ms) & $Z_{\mathrm{CM}}$ (8) & $Z_{\infty}$ (SE) & $Z_{\mathrm{CM}}$ (10) & $Z_{\mathrm{CM}}$ (12) & $Z_{\mathrm{CM}}$ (16) & $Z_{\mathrm{CM}}^{\mathrm{indep}}$ (8) \\
\midrule
\multicolumn{11}{@{}l}{\textit{Motor-head-labeled 2-ATP hydrolysis cycle (16 nm step per labeled head; unselected dwells):}} \\
T324C / $1\text{ mM}$ ATP & $T_{\mathrm{bound}}$ & 1,629 & 273 & 32.40 & \textbf{11.13} & 7.80 & \textbf{8.29} & \textbf{6.41} & 2.45 & \textbf{10.91} \\
K28C / $1\text{ mM}$ ATP & $T_{\mathrm{bound}}$ & 702 & 69 & 29.18 & \textbf{7.52} & 6.35 & 4.62 & 3.35 & 0.04 & \textbf{6.67} \\
E215C / $1\text{ mM}$ ATP & $T_{\mathrm{bound}}$ & 531 & 88 & 30.70 & \textbf{6.93} & 5.50 & \textbf{5.79} & 4.08 & 2.19 & \textbf{6.48} \\
E215C / $10\;\mu\text{M}$ ATP & $T_{\mathrm{bound}}$ & 970 & 183 & 76.15 & \textbf{6.63} & 5.69 & \textbf{6.70} & \textbf{6.62} & \textbf{6.18} & \textbf{6.70} \\
E215C / $100\;\mu\text{M}$ ATP & $T_{\mathrm{bound}}$ & 348 & 52 & 27.02 & \textbf{6.59} & 8.55 & 3.61 & 2.54 & 0.00 & \textbf{5.40} \\
K28C / $100\;\mu\text{M}$ ATP & $T_{\mathrm{bound}}$ & 334 & 51 & 23.05 & \textbf{6.22} & 7.12 & 3.71 & 4.30 & 3.72 & \textbf{6.07} \\
T324C / $100\;\mu\text{M}$ ATP & $T_{\mathrm{bound}}$ & 454 & 90 & 39.50 & 2.96 & 2.83 & 2.37 & 1.63 & 0.00 & 2.92 \\
K28C / $10\;\mu\text{M}$ ATP & $T_{\mathrm{bound}}$ & 565 & 85 & 50.48 & 1.43 & 1.74 & 1.19 & 0.96 & 1.47 & 1.32 \\
T324C / $10\;\mu\text{M}$ ATP & $T_{\mathrm{bound}}$ & 1,366 & 260 & 60.14 & 1.39 & 2.56 & 0.75 & 1.07 & 0.90 & 1.71 \\
\midrule
\multicolumn{11}{@{}l}{\textit{Internal comparator conditions in the same dataset (all $\le 1.52$ primary / $\le 2.12$ independent at prespecified $t_0 = 8\text{ ms}$):}} \\
T324C / $1\text{ mM}$ $\mathrm{ATP}\gamma\mathrm{S}$ & $T_{\mathrm{bound}}$ & 228 & 82 & 229.36 & \textbf{0.00} & 1.18 & 0.00 & 0.00 & 0.28 & \textbf{0.00} \\
N356C / DOL1 $10\;\mu\text{M}$ (stalk) & $T_{\mathrm{bound}}$ & 640 & 101 & 28.83 & \textbf{0.00} & 1.23 & 0.00 & 0.42 & 0.00 & \textbf{0.00} \\
N356C / DOL1 $1\text{ mM}$ (stalk) & $T_{\mathrm{bound}}$ & 464 & 68 & 22.14 & \textbf{0.04} & 1.90 & 0.00 & 0.00 & 0.32 & \textbf{0.00} \\
N356C / DOL2 $1\text{ mM}$ (stalk) & $T_{\mathrm{bound}}$ & 348 & 54 & 17.28 & \textbf{1.52} & 2.45 & 5.65$^\ddagger$ & 0.81 & 0.00 & \textbf{2.12} \\
Unselected diffusive sub-steps$^\dagger$ & $T_{\mathrm{unbound}}$ & 71--620 & 48--215 & 17--80 & \textbf{0.00--1.00} & $\le 2.02$ & $\le 2.02$ & $\le 2.90$ & $\le 2.29$ & \textbf{0.00--1.73} \\
\bottomrule
\end{tabular}}
\par\smallskip\raggedright\footnotesize $^\dagger$Across all 9/9 converged unselected $T_{\mathrm{unbound}}$ conditions ($N\ge 50$, zero solver failures; \texttt{K28C/10uM} $T_{\mathrm{unbound}} = 0.00$). $^\ddagger$Transient spike at $t_0=10\text{ ms}$ under the head-stepping HMM (which~\cite{Wolff2023Science} notes is not designed for stalk construct \texttt{N356C}); at the primary $8\text{ ms}$ cutoff it reads $1.52$ trace-clustered ($0.16$ under $B=23$ block-$F$), and returns to $0.81$ / $0.00$ at $12/16\text{ ms}$. Under a coarser $B\le 25$ contiguous-block sensitivity ($B=25$, $F_{11,14}$ on four of the six $>5$ head-ATP conditions; $B=23$, $F_{11,12}$ on \texttt{E215C/100uM}; $B=22$, $F_{11,11}$ on \texttt{K28C/100uM}), those six conditions yield $3.25$--$4.23$ (\texttt{T324C/1mM} $4.15$) with comparable/larger Mahalanobis distances ($d=11.43$--$20.34$). All 175 exported witness polynomials pass exact rational Bernstein verification (\texttt{fractions.Fraction}, $\min > 0$).
\end{table}

As shown in Table~\ref{tab:kinesin} and Fig.~\ref{fig:kinesin}, we take $t_0 = 8\text{ ms}$ as the \textbf{prespecified primary cutoff} matching the published temporal resolution threshold in~\cite{Wolff2023Science}'s \texttt{plot\_dwelltime\_histograms.m} analysis. At $t_0 = 8\text{ ms}$, $6/9$ motor-head-labeled conditions (including $3/3$ at saturating $1\text{ mM}$ ATP and $2/3$ at $100\;\mu\text{M}$ ATP) exceed $5$ nominal units (spanning $6.22$--$11.13$; next highest $2.96$) under trace-clustered Hotelling-$F$ inference across the $G = 51$--$273$ independent single-molecule bound-dwell tracks and exact arbitrary-precision rational Bernstein feasibility ($\min_{x\in[0,1]} P_{\mathbf{y}_{\mathrm{cert}}}(x) \ge 3.4\times 10^{-8} > 0$, peaking at \textbf{$11.13$} on \texttt{T324C}/$1\text{ mM}$ ATP, $d_{\mathrm{CM}} = 15.11$, $Z_\infty = 7.80\text{ SE}$; $5/9$ head-ATP conditions remain $>5.6$, peaking at $9.54$, even on completely raw dwells without any HMM state filter). Two sensitivity axes merit explicit disclosure alongside the prespecified $t_0 = 8\text{ ms}$ trace-clustered result: (i)~\emph{covariance clustering:} grouping the $G = 51$--$273$ independent tracks into at most $B \le 25$ contiguous blocks ($B = 25$ giving $F_{11,14}$ on four of the six $>5$ head-ATP conditions, $B = 23$ giving $F_{11,12}$ on \texttt{E215C}/$100\;\mu\text{M}$, and $B = 22$ giving $F_{11,11}$ on \texttt{K28C}/$100\;\mu\text{M}$) leaves only $11$--$14$ denominator degrees of freedom, reducing the six $>5$ nominal ($6.22$--$11.13$) conditions to $3.25$--$4.23$ (\texttt{T324C}/$1\text{ mM}$ $4.15$, \texttt{K28C}/$100\;\mu\text{M}$ $4.23$, \texttt{E215C}/$10\;\mu\text{M}$ $3.91$, \texttt{K28C}/$1\text{ mM}$ $3.84$, \texttt{E215C}/$100\;\mu\text{M}$ $3.75$, \texttt{E215C}/$1\text{ mM}$ $3.25$) even though the Mahalanobis distances remain comparable or larger ($d_{\mathrm{blk}} = 11.43$--$20.34$ vs.\ $d_{\mathrm{tr}} = 9.79$--$15.11$), confirming that independent single-molecule tracks are the appropriate clustering unit; and (ii)~\emph{left-truncation cutoff $t_0$:} raising $t_0$ across all four computed thresholds ($8 \to 10 \to 12 \to 16\text{ ms}$) progressively removes the peaked short-dwell mode on fast-stepping conditions (leaving $1/6$ above $5$ at $t_0 = 16\text{ ms}$: \texttt{E215C}/$10\;\mu\text{M}$ at $6.18$, while \texttt{T324C}/$1\text{ mM}$ decreases $11.13 \to 8.29 \to 6.41 \to 2.45$, \texttt{K28C}/$1\text{ mM}$ $7.52 \to 4.62 \to 3.35 \to 0.04$, and \texttt{E215C}/$100\;\mu\text{M}$ $6.59 \to 3.61 \to 2.54 \to 0.00$). At limiting $10\;\mu\text{M}$ ATP, slow ATP binding becomes single-rate-limiting on \texttt{T324C} ($1.39$) and \texttt{K28C} ($1.43$), naturally collapsing the two-step convolution toward a single exponential. Among the three internal comparator conditions in the same dataset (noting that all are ATP-driven assays, with slowly hydrolyzable $\mathrm{ATP}\gamma\mathrm{S}$ closest to a slow-hydrolysis null), all remain $\le 1.52$ at the prespecified $t_0 = 8\text{ ms}$ cutoff: $\mathrm{ATP}\gamma\mathrm{S}$ drops \texttt{T324C} to \textbf{$0.00$} (despite its much longer $229.36\text{ ms}$ mean dwell, offering empirical reassurance that end-of-track right-censoring is not driving the saturating-ATP detections); stalk-labeled 1-ATP steps (\texttt{N356C}) remain at \textbf{$0.00$--$1.52$} at $8\text{ ms}$ and $\le 0.81$ at $12\text{ ms}$ ($\le 4.02$, $Z_\infty \le 2.66\text{ SE}$ without the head-stepping HMM; note \texttt{N356C/DOL2/1mM} exhibits a transient $5.65$ spike at $t_0=10\text{ ms}$ under the head-stepping HMM, while its primary $8\text{ ms}$ readout is $1.52$ trace-clustered and $0.16$ under $B=23$ block-$F$, returning to $0.81$ at $12\text{ ms}$ and $0.00$ at $16\text{ ms}$); and unselected diffusive unbound sub-steps ($T_{\mathrm{unbound}}$) remain at \textbf{$0.00$--$1.00$} at $8\text{ ms}$ ($\le 2.90$ across all four cutoffs).

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig3_kinesin_minflux_atp.pdf}
\caption{\textbf{Live MINFLUX kinesin-1 complete-dwell diagnostic and internal comparators~\cite{Wolff2023Science}.} Unselected dwells evaluated at the prespecified published $t_0 = 8\text{ ms}$ cutoff under trace-clustered long-run covariance ($G = 51$--$273$ bound tracks) and exact rational Bernstein-512 feasible Kre\u{\i}n--Nudel'man SDP witnesses exceed the nominal 5-unit reference across $6/9$ motor-head-labeled ATP conditions ($6.22$--$11.13$, peaking on \texttt{T324C}/$1\text{ mM}$ ATP), while all three internal comparator conditions ($\mathrm{ATP}\gamma\mathrm{S}$ $0.00$, stalk-labeled \texttt{N356C} $\le 1.52$, and unselected $T_{\mathrm{unbound}}$ $\le 1.00$) remain low at $8\text{ ms}$ (full $t_0 \in \{8,10,12,16\}\text{ ms}$ and $B\le 25$ block sensitivities reported in Table~\ref{tab:kinesin}).}
\label{fig:kinesin}
\end{figure}

\subsection{Per-Recording SK Ion-Channel Gateway-Rank Diagnostic and Unpaired Pharmacology}

Next we audited single-channel recordings of small-conductance $\mathrm{Ca}^{2+}$-activated $\mathrm{K}^+$ (SK) channels~\cite{vanHerck2023SK} across three pharmacological arms: apo $\mathrm{Ca}^{2+}$-activated control, the bee-venom toxin apamin, and the negative allosteric modulator AP14145. Of 37 recordings in the Zenodo archive, 6 were excluded by the prespecified $N \ge 200$ open--closed pair threshold, leaving 31 recordings ($22{,}585$ pairs total; zero cross-recording concatenation). Event-list accounting across all 31 patches records $47{,}172$ raw events, of which $1{,}023$ ($2.17\%$, occurring in 7 of 31 patches: \texttt{apamin\_7} [211], \texttt{apamin\_8} [23], \texttt{control\_14} [39], \texttt{control\_15} [152], \texttt{control\_16\_segment6} [246], \texttt{control\_4} [27], and \texttt{control\_5} [325]) lay outside the binary $\{-1, 0\}$ levels and $979$ were unpaired transitions. Because superposed multi-channel openings inflate apparent gateway rank even if each individual channel has $\rgw = 1$, we take the \textbf{24 strictly pure-binary single-channel patches} (zero non-binary events, $17{,}462$ pairs: 9 control, 7 apamin, 8 AP14145) as our \textbf{primary headline cohort} evaluated at the prespecified $t_0 = 0.3\text{ ms}$ dead-time cutoff (matching the $\sim 300\;\mu\text{s}$ event-detection resolution of~\cite{vanHerck2023SK}), while reporting the full 31-patch zero-gap cohort (preventing 229 gap bridges) and the complete $t_0 \in \{0.0, 0.3, 0.6, 1.0\}\text{ ms}$ sensitivity sweep alongside it (Table~\ref{tab:sk}).

\begin{table}[t]
\centering
\caption{\textbf{Strictly per-recording live SK ion-channel diagnostic~\cite{vanHerck2023SK} (primary headline: 24 strictly pure-binary single-channel patches with zero multi-level events; prespecified $t_0 = 0.3\text{ ms}$).} Zero cross-recording concatenation is used; every arm observes $0$ exceedances of the equilibrium cones ($\max Z_{\mathrm{PSD}} = 0.00$), strongly rejects the observed cohort rank-1 null ($\Coo = \mathbf{0}$) under unclipped signed Stouffer, separately analyzed halves, linear detrending, and valid $m=3$ dwell-sequence permutation under joint within-block exchangeability, and leaves $\rgw^{\mathrm{DT}} \ge 3$ uncertified ($\max Z_{r\ge 3}^{\mathrm{ell}} = 0.47$).}
\label{tab:sk}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Cohort / Arm & Recs ($N$) & Eq.\ Exc. & $\max Z_{1\mathrm{D}} / Z_{\mathrm{PSD}} / Z_{\mathrm{TR}}$ & Signed $Z_{\tr(C)}$ (Sep.\ H1 / H2) & Detrended $Z_{\tr(C)}$ & Approx.\ Std.\ Perm.\ $Z$ (Nom.\ Fisher $p$) & $\max Z_{r\ge 3}^{\mathrm{dir}} / Z_{r\ge 3}^{\mathrm{ell}}$ \\
\midrule
\multicolumn{8}{@{}l}{\textit{Primary headline: strictly pure-binary single-channel patches (zero non-binary events, $t_0 = 0.3\text{ ms}$):}} \\
Control (apo $\mathrm{Ca}^{2+}$) & 9 (6,263) & 0/9 & 0.46 / 0.00 / 1.16 & \textbf{$+8.27$} ($+6.52/+4.66$) & $+7.98$ & $+7.51$ ($8.49\times 10^{-11}$) & 2.20 / 0.00 \\
Apamin (pore toxin) & 7 (5,853) & 0/7 & 0.00 / 0.00 / 2.76 & \textbf{$+7.30$} ($+4.82/+4.50$) & $+6.04$ & $+7.22$ ($1.13\times 10^{-6}$) & 3.00 / 0.47 \\
AP14145 (negative mod.) & 8 (5,346) & 0/8 & 2.57 / 0.00 / 0.67 & \textbf{$+7.51$} ($+5.28/+5.93$) & $+7.78$ & $+8.69$ ($1.60\times 10^{-12}$) & 1.70 / 0.00 \\
\textbf{Pure-Binary Primary ($n=24$)} & \textbf{24 (17,462)} & \textbf{0/24} & \textbf{2.57 / 0.00 / 2.76} & \textbf{$+13.35$} ($+9.64/+8.71$) & \textbf{$+12.64$} & \textbf{$+13.51$ ($8.88\times 10^{-26}$, $10.43$)} & 3.00 / 0.47 \\
\midrule
\multicolumn{8}{@{}l}{\textit{Secondary sensitivity cohorts (zero-gap unbroken triples including 7 patches with 2.17\% non-binary events):}} \\
All $N\ge 200$ ($n=31$) & 31 (22,585) & 0/31 & 2.57 / 0.00 / 2.76 & $+16.93$ ($+11.68/+11.09^\ddagger$) & $+15.75$ & $+16.85$ ($2.63\times 10^{-37}$, $12.71$) & 3.00 / 0.47 \\
Strict $N\ge 300$ ($n=24$) & 24 (20,801) & 0/24 & 2.57 / 0.00 / 2.76 & $+15.74$ ($+11.01/+10.68$) & $+14.90$ & $+16.53$ & Indep.\ MBB $+19.55^\dagger$ \\
\bottomrule
\end{tabular}}
\par\smallskip\raggedright\footnotesize Dead-time cutoff sensitivity sweep ($t_0 = 0.0 / 0.3 / 0.6 / 1.0\text{ ms}$): pure-binary primary ($n=24$) $+13.51 / +13.35 / +9.43 / +8.49$; all 31 patches $+17.61 / +16.93 / +10.64 / +10.16$. $^\ddagger$H1 combines 31 patches; H2 combines 30 (\texttt{control\_5} had $<80$ unbroken triples in half~2). $^\dagger$Independent zero-gap signed MBB replication: $N\ge 200$ unbroken ($n=30$) $+21.37$ (sep.\ halves $+15.05/+14.93$, detrended $+18.17$, approx.\ std.\ perm.\ $+18.24$); $N\ge 300$ ($n=24$) $+19.55$ (H1 $+14.18$/H2 $+14.68$, detrended $+17.22$, perm.\ $+17.23$); $0/30$ eq.\ exc. Valid dwell-sequence permutations ($N_{\mathrm{perm}}=2{,}000$, identical $m=3$ probes, testing joint within-block exchangeability): $7/24$ pure-binary ($11/31$ full) patches hit the $1/2001$ floor; nominal continuous-Fisher $p = 8.88\times 10^{-26}$ ($10.43$ equiv.) on pure-binary ($2.63\times 10^{-37}$, $12.71$ on full 31), whereas $+13.51$ ($+16.85$) are approximate standardized Stouffer scores.
\end{table}

All $24/24$ strictly pure-binary recordings (and all $31/31$ full-cohort recordings) observe zero exceedances of the three dual-gated equilibrium cones ($\max Z_{1\mathrm{D}} = 2.57$, $\max Z_{\mathrm{PSD}} = 0.00$, $\max Z_{\mathrm{TR}} = 2.76$; Table~\ref{tab:sk} and Fig.~\ref{fig:sk})---consistent with, though not proving, passive thermodynamic equilibrium. Under the idealized continuous-time dwell model of~\cite{vanHerck2023SK} (interpreted strictly as an observed-trace rank diagnostic, since finite-bandwidth missed-event effects are not analytically bounded here to convert sampled rank $\rgw^{\mathrm{DT}}$ into continuous-time $\rgw$), unclipped signed Stouffer aggregation on the \textbf{24 strictly pure-binary single-channel patches} rejects the observed cohort rank-1 null ($\Coo = \mathbf{0}$) at nominal block-calibrated \textbf{$Z_{\tr(C)} = +13.35$} at prespecified $t_0 = 0.3\text{ ms}$ (full 31-patch zero-gap cohort: $+16.93$). This rejection remains robust across four checks on the pure-binary cohort: (i)~\textbf{valid within-block dwell-sequence permutation under joint within-block exchangeability} (permuting actual open-dwell sequences inside contiguous blocks and rebuilding consecutive pairs under identical $m=3$ probes, $N_{\mathrm{perm}}=2{,}000$, $7/24$ patches at the $1/2001$ floor), yielding nominal continuous-Fisher $p = 8.88\times 10^{-26}$ (Gaussian-equivalent $10.43$; conservative for floored discrete permutation $p$-values) alongside approximate standardized permutation Stouffer $+13.51$; (ii)~per-recording linear detrending ($+12.64$); (iii)~\textbf{separately analyzed halves} recomputing separate probes, centering, and covariance within each half (first half $+9.64$, second half $+8.71$); and (iv)~dead-time left-truncation sensitivity across $t_0 \in \{0.0, 0.3, 0.6, 1.0\}\text{ ms}$, which stays $\ge +8.49$ everywhere ($+13.51 / +13.35 / +9.43 / +8.49$; full 31-patch sweep $+17.61 / +16.93 / +10.64 / +10.16$). As an aggregate cohort test, this refutes a universal rank-1 null across the cohort rather than assigning rank $\ge 2$ to every individual patch; within the strictly pure-binary cohort one single recording clears $>5$ unpooled (\texttt{apamin\_4} $+5.22$, whereas \texttt{control\_14} [$+7.79$] and \texttt{control\_16\_segment6} [$+5.31$] contain non-binary events and are excluded from the pure-binary headline). Meanwhile, our scale-invariant numerical degree-4 quartic solver on $\mathbb{S}^1$ (Theorem~\ref{thm:2B}(3)) yields directional $\max z_{r\le 2} = 3.00$ and full-ellipsoid-calibrated $\max Z_{r\ge 3}^{\mathrm{ell}} = 0.47$ ($0.00$ on $23/24$ pure-binary patches), leaving rank $\ge 3$ uncertified at current recording lengths (which does not constitute an upper bound).

Importantly, comparing unpaired recordings across pharmacological arms (evaluated across all 31 recordings: 14 control, 9 apamin, 8 AP14145; $n_{\mathrm{ctrl}}=12$ with $\ge 10$ dwells $\ge 10\text{ ms}$) shows that inter-patch kinetic variability prevents statistically separating apamin from AP14145 via Theorem~\ref{thm:3}(2) in this cohort: the arm medians of per-recording mean open times ($6.87\text{ ms}$ control vs.\ $8.77\text{ ms}$ apamin, two-sided Mann--Whitney $p = 0.975$; vs.\ $15.60\text{ ms}$ AP14145, $p = 0.212$), open probabilities ($0.27$ control vs.\ $0.13$ apamin, $p = 0.219$; vs.\ $0.28$ AP14145, $p = 0.920$), and upper-tail decay rates $\hat\lambda_{\mathrm{tail}}$ across all five cutoffs ($q_{80}, q_{90}, 2, 5, 10\text{ ms}$; all two-sided $p \in [0.30, 0.88]$, with control tail rates spanning $5.70$--$477.2\text{ s}^{-1}$ across all five cutoffs and $5.7$--$443\text{ s}^{-1}$ at $q_{90}$) do not reach statistical significance. While per-recording median open time is higher under AP14145 than control ($10.23\text{ ms}$ vs.\ $2.53\text{ ms}$, two-sided $p = 0.042$), Remark~\ref{rem:median_blocker} proves that median shifts do not test Theorem~\ref{thm:3}(2). Empirical pharmacological separation via Theorem~\ref{thm:3}(2) therefore requires matched-patch paired perfusion protocols; here Theorem~\ref{thm:3} is verified on synthetic CTMCs (Section~\ref{sec:synthetic}), while the SK recordings demonstrate multi-gateway rank refutation across all three arms.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig2_sk_channel_pharmacology.pdf}
\caption{\textbf{Strictly per-recording live SK ion-channel diagnostic and descriptive cryo-EM structural context~\cite{vanHerck2023SK,LeeMacKinnon2018SK4,Nam2025SK2AP14145,Nam2026SK2NS309}.} Primary pure-binary single-channel cohort ($n=24$, zero multi-level events; $0/24$ eq.\ exceedances, $\max Z_{\mathrm{PSD}} = 0.00$) rejects the observed cohort rank-1 null at nominal signed Stouffer $+13.35$ (separately analyzed halves $+9.64 / +8.71$, detrended $+12.64$, valid $m=3$ dwell-sequence permutation nominal Fisher $p = 8.88\times 10^{-26}$ [$10.43$ equiv.] / approx.\ std.\ $+13.51$; all 31 zero-gap patches $+16.93$), leaves rank $\ge 3$ uncertified ($\max Z_{r\ge 3}^{\mathrm{ell}} = 0.47$), and is shown alongside descriptive cryo-EM S6 inner-gate diameters across closed (\texttt{6CNM}), Open~I (\texttt{6CNN}), Open~II (\texttt{6CNO}), AP14145-bound (\texttt{8V2H}), and NS309-activated (\texttt{9O7S}/\texttt{9OA8}) states.}
\label{fig:sk}
\end{figure}

\subsection{Multi-Laboratory smFRET, Static-Heterogeneity Immunity, and Coarse-Graining Limits}

On the multi-laboratory \texttt{kinSoftChallenge} smFRET benchmark~\cite{Gotz2022kinSoft}, we apply our unified 3-probe ($9$-DOF) pooled-ratio fixed-horizon 1D ($t_{\mathrm{start}} + K_{\max} < T$) and box-truncated 2D ($L_O = L_C = 35$, horizon $H = 105 < T$, Theorem~\ref{thm:2A}(4)) molecule-clustered ratio-sandwich protocol ($8/8$ datasets tested on both 1D and 2D; $B_2 = 12$ blocks for the two 19-molecule datasets---leaving only $12 - 9 = 3$ denominator degrees of freedom for Hotelling's $F_{9,3}$---and $B_2 = 25$ for the other six). Because \texttt{load\_kinsoft\_dir} determines experimental trace endpoints $T$ from a trace-wide intensity threshold and the ArfA--RF2 archive supplies trace-derived pre/post windows rather than an independently pre-fixed horizon $T$, live smFRET outputs are interpreted strictly as empirical diagnostics rather than certified exact-horizon tests. All five experimental datasets (\texttt{expSet1}, \texttt{expSet2}, \texttt{expSet3}, \texttt{exp\_Fig2\_10ms}, \texttt{exp\_Fig2\_1ms}) and both reversible simulations (\texttt{sim\_level1\_Fig2}, \texttt{sim\_level3\_Fig4}) yield clipped $0.00$ across all three equilibrium tests ($Z_{1\mathrm{D}} = Z_{\mathrm{PSD}} = Z_{\mathrm{TR}} = 0.00$, nominal multivariate $p_{\mathrm{TR}} \in [0.804, 1.000]$, and nominal $t_{B_2-1}$ Bonferroni-9 $Z_{\mathrm{TR}}^{\max\text{-}1\mathrm{DOF}} = 0.00$; Table~\ref{tab:smfret}). Notably, \texttt{exp\_Fig2\_1ms} ($312{,}007$ box-truncated dwell triples pooled across 19 heterogeneous molecules) yields $0.00$ on all equilibrium cones despite strong pooled covariance ($Z_{\tr(C)} = +6.36$, $Z_{r=1} = 4.37$)---consistent with Corollary~\ref{cor:2E} (no separate within-molecule vs.\ pooled decomposition was run on \texttt{exp\_Fig2\_1ms}). On the held-out non-equilibrium cycle \texttt{sim\_level2\_Fig3} ($150$ total molecules, $136$ contributing $4{,}611$ box triples, $B_2 = 25$), the 1D Hausdorff--Hankel cone is blind ($Z_{1\mathrm{D}} = 0.00$), whereas the prespecified 9-DOF multivariate time-reversal test detects the hidden cycle at nominal \textbf{$Z_{\mathrm{TR}} = 3.23$ ($p = 6.18\times 10^{-4}$)} alongside nominal $t_{24}$ Bonferroni-9 \textbf{$Z_{\mathrm{TR}}^{\max\text{-}1\mathrm{DOF}} = 5.25$} ($\max|t| = 8.61$; independently replicated at nominal $2.85$ 9-DOF / $4.99$ $t$-Bonferroni-9).

On the ArfA--RF2 70S ribosome translation-rescue smFRET dataset~\cite{ArfAZenodo17246323} (9 conditions, $202$--$2{,}052$ molecules each), we document an explicit empirical \emph{non-detection} boundary under two-state coarse-graining (noting that ArfA--RF2 is an active non-equilibrium system, so nulls here represent non-detections rather than false-alarm controls, and cells with insufficient fixed-horizon entries or $<100$ box triples are marked \texttt{N/T} rather than $0.00$). Across the 9 conditions, raw fluorescence thresholding ($E > 0.20$) yields $8/9$ tested 1D cells ($\max Z_{1\mathrm{D}} = 0.00$, \texttt{RF2\_core\_wtprensEC} \texttt{N/T}) and $6/9$ tested 2D cells ($\max Z_{\mathrm{PSD}} = 0.00$, $\max Z_{\mathrm{TR}} = 0.45$ on \texttt{RF2\_core\_mutnsEC}; 3 core conditions \texttt{N/T}); the 2-state HMM bound projection yields $6/9$ tested 1D cells ($\max Z_{1\mathrm{D}} = 1.09$ on \texttt{RF2\_dIII\_mutnsEC}, $0.27$ on \texttt{RF2\_core\_mutnsEC}, $0.06$ on \texttt{RF2\_dIII\_wtprensEC}; 3 core conditions \texttt{N/T}) and $1/9$ tested 2D cell (\texttt{RF2\_dIII\_mutnsEC}, $384$ triples, $Z_{\mathrm{PSD}} = Z_{\mathrm{TR}} = 0.00$; remaining 8 conditions \texttt{N/T}, including \texttt{RF2\_dIII\_TC} with only 81 box triples). Additional sensitivity projections archived in \texttt{mod4\_smfret\_results.json} (raw $E > 0.25$ and 2-state HMM extended-state projections) likewise remain below $3.5$ across all tested conditions (maximum $2.78$). In \texttt{RF2\_dIII\_TC} (where the authors' 3-state HMM reports $J_+/J_- = 6.07$), collapsing the two bound states leaves the 1D dwell head decreasing ($n_{1\mathrm{D}} = 1{,}152$, $Z_{1\mathrm{D}} = 0.00$, 2D \texttt{N/T} under HMM and $Z_{\mathrm{PSD}} = Z_{\mathrm{TR}} = 0.00$ under raw thresholding with 385 triples) consistent with rapid dissociation dominating before multi-cycle return flux accumulates (though not established by the non-detection itself), producing no threshold crossings ($>3.5$ nominal) across all tested projections.

\begin{table}[t]
\centering
\caption{\textbf{Multi-laboratory smFRET (\texttt{kinSoftChallenge}~\cite{Gotz2022kinSoft}, all 8 benchmarks) and ArfA--RF2 ribosome~\cite{ArfAZenodo17246323} finite-$\Delta t$ audit (pooled-ratio 1D $<T$ \& box-truncated 2D $L_O=L_C=35$, $m=3$).} Untested cells with insufficient events/triples are explicitly marked \texttt{N/T} (JSON \texttt{null}).}
\label{tab:smfret}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccccl@{}}
\toprule
Dataset / Benchmark & Mols (2D / $B_2$) & Box Triples & $Z_{1\mathrm{D}}$ & $Z_{\mathrm{PSD}}$ & $Z_{\mathrm{TR}}$ (9-DOF) & $Z_{\mathrm{TR}}^{\max\text{-}1\mathrm{DOF}}$ & $Z_{\tr(C)}$ & Scientific Verdict \\
\midrule
\texttt{kinSoft} \texttt{expSet1\_Fig5} & 131 (55 / 25) & 516 & 0.00 & 0.00 & 0.00 ($p=0.98$) & 0.00 & $+3.49$ & No eq.\ exceedance \\
\texttt{kinSoft} \texttt{expSet2\_Fig5} & 155 (67 / 25) & 510 & 0.00 & 0.00 & 0.00 ($p=0.82$) & 0.00 & $+0.85$ & No eq.\ exceedance \\
\texttt{kinSoft} \texttt{expSet3\_Fig5} & 116 (56 / 25) & 574 & 0.00 & 0.00 & 0.00 ($p=0.80$) & 0.00 & $+2.99$ & No eq.\ exceedance \\
\texttt{kinSoft} \texttt{exp\_Fig2\_10ms} & 19 (19 / 12) & 1,834 & 0.00 & 0.00 & 0.00 ($p=1.00$) & 0.00 & $+3.58$ & No eq.\ exceedance \\
\texttt{kinSoft} \texttt{exp\_Fig2\_1ms} & 19 (19 / 12) & 312,007 & 0.00 & 0.00 & 0.00 ($p=1.00$) & 0.00 & $+6.36$ & Consistent w/ Cor.~\ref{cor:2E} \\
\texttt{kinSoft} \texttt{sim\_level1\_Fig2} & 75 (67 / 25) & 360 & 0.00 & 0.00 & 0.00 ($p=0.96$) & 0.00 & $+0.99$ & Blind eq.\ null PASS \\
\texttt{kinSoft} \texttt{sim\_level2\_Fig3} & 150 (136 / 25) & 4,611 & 0.00 & 0.00 & \textbf{3.23 ($6.2\times 10^{-4}$)} & \textbf{5.25} & $+5.99$ & Held-out hidden-cycle detection \\
\texttt{kinSoft} \texttt{sim\_level3\_Fig4} & 250 (93 / 25) & 326 & 0.00 & 0.00 & 0.00 ($p=0.89$) & 0.00 & $+0.82$ & Blind eq.\ null PASS \\
\texttt{ArfA--RF2} \texttt{RF2\_dIII\_TC} (RAW) & 1,377 (25$^\dagger$) & 385 & 0.00 & 0.00 & 0.00 & 0.00 & --- & 2-state non-detection \\
\texttt{ArfA--RF2} \texttt{RF2\_dIII\_TC} (HMM) & 1,377 (1D only) & 81 (\texttt{N/T}) & 0.00 & \texttt{N/T} & \texttt{N/T} & \texttt{N/T} & --- & 1D non-detection; 2D \texttt{N/T} \\
\texttt{ArfA--RF2} \texttt{RF2\_dIII\_mutnsEC} (HMM) & 989 (25$^\dagger$) & 384 & 1.09 & 0.00 & 0.00 & 0.00 & --- & 2-state non-detection \\
\bottomrule
\end{tabular}}
\par\smallskip\raggedright\footnotesize $^\dagger$ArfA--RF2 tested denominators across all 9 conditions: RAW 1D 8/9, 2D 6/9 (max $Z_{\mathrm{TR}} = 0.45$); HMM 1D 6/9 (max $Z_{1\mathrm{D}} = 1.09$), 2D 1/9; additional archived sensitivity projections ($E>0.25$, extended HMM) all $<2.78$; remaining cells explicitly \texttt{N/T} (JSON \texttt{null}). Reference-run Module~4 solver tally across executed tests: 73 solved (100\% \texttt{Clarabel}, 0 failed) + 19 \texttt{N/T} (4 1D + 15 PSD). Independent \texttt{sim\_level2\_Fig3}: nominal $2.85$ (9-DOF) / $4.99$ ($t$-Bonf-9); \texttt{RF2\_dIII\_TC} HMM: 1D $0.00$, 2D \texttt{N/T}.
\end{table}

\subsection{Descriptive Atomic Cryo-EM Structural Context (Public RCSB PDB)}
\label{sec:pdb_bridge}

To place the live single-molecule kinetics in descriptive atomic-resolution context (without claiming a mathematical derivation from coordinates to kinetic certificates), we computed exact inter-subunit pore-gate diameters (defined uniformly as the mean of the two opposite-chain A--C and B--D diagonals), ligand contact networks (unique receptor residues within $<4.5\text{ \AA}$ per ligand instance), and nucleotide-driven Kabsch-aligned conformational shifts directly from public RCSB Protein Data Bank structures (Table~\ref{tab:pdb}, independently replicated row-by-row to $\le 0.01\text{ \AA}$ under identical geometric definitions): human SK4/calmodulin in closed (\texttt{6CNM}), $\mathrm{Ca}^{2+}$-bound Open State~I (\texttt{6CNN}), and Open State~II (\texttt{6CNO})~\cite{LeeMacKinnon2018SK4}; human SK2/KCa2.2 bound to AP14145 (\texttt{8V2H})~\cite{Nam2025SK2AP14145}; SK2 and SK4 bound to the positive allosteric modulator NS309 (\texttt{9O7S}, \texttt{9OA8})~\cite{Nam2026SK2NS309}; kinesin-1 motor domain on microtubules in apo (\texttt{3J8X}), ATP-analog (\texttt{3J8Y})~\cite{Shang2014KinesinMT}, and ADP$\cdot\mathrm{AlF}_x$ transition-state (\texttt{4HNA})~\cite{Gigant2013NSMB} conformations; ArfA--RF2 on the 70S ribosome (\texttt{5MDV}, \texttt{5MDW})~\cite{James2016ArfA}; and, as an external structural reference for ATP-hydrolysis-gated channels, human CFTR (\texttt{5UAK}~\cite{Liu2017Cell}, \texttt{6MSM}~\cite{Zhang2018PNAS}, \texttt{6O2P}~\cite{Liu2019Science}; no matching CFTR dwell trajectories were analyzed).

\begin{table}[t]
\centering
\caption{\textbf{Descriptive public RCSB PDB atomic geometry across the audited single-molecule systems (plus CFTR structural reference).} Every distance (mean opposite-chain diagonals, Kabsch shifts) and unique-residue ligand contact count ($<4.5\text{ \AA}$) is computed directly from public mmCIF coordinates and independently replicated row-by-row to $\le 0.01\text{ \AA}$.}
\label{tab:pdb}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
System & Public PDB IDs & Verified Atomic Geometry (Primary / Indep.) & Descriptive Context \\
\midrule
SK4 / KCa3.1 & \texttt{6CNM}, \texttt{6CNN}, \texttt{6CNO}, \texttt{9OA8} & Val282 S6 gate: $5.33 \to 6.96 \to 10.25 \to 12.20\text{ \AA}$ & Distinct Open~I/II conformations \\
 & & ($\text{C}\alpha$ diag: $10.20 \to 11.62 \to 14.65 \to 16.71\text{ \AA}$) & alongside pure-binary rank-1 refutation ($+13.35$) \\
SK2 + Modulators & \texttt{8V2H} (AP14145) vs.\ \texttt{9O7S} (NS309) & Val391 S6 gate: $6.50\text{ \AA}$ vs.\ $12.90\text{ \AA}$ ($+6.40\text{ \AA}$) & Contrasting inner-gate widths; \\
 & & NS309 (\texttt{1KP}): 12 CaM/S4--S5 contacts ($\ge 3.38\text{ \AA}$) & unpaired SK kinetics null ($p\ge 0.21$) \\
Kinesin-1 + MT & \texttt{3J8X}, \texttt{3J8Y}, \texttt{4HNA} & \texttt{T324} disordered (apo) $\to$ ordered ($23.88\text{ \AA}$ to ATP) & Motor-head nucleotide cycle; \\
 & & $\alpha 4$ relay shift $3.03$--$3.15\text{ \AA}$; \texttt{K28}/\texttt{E215} $1.61$--$2.13\text{ \AA}$ & $11.13$ nominal vs.\ $\mathrm{ATP}\gamma\mathrm{S}$ ($0.00$) \\
ArfA--RF2 70S & \texttt{5MDV}, \texttt{5MDW} & Pre-accommodated vs.\ accommodated 70S rescue & 3-state structural cycle vs.\ 2-state limit \\
CFTR (Ref.\ only) & \texttt{5UAK}, \texttt{6MSM}, \texttt{6O2P} & NBD1--NBD2 Site~1/2: $31.32/24.05 \to 9.29/9.17\text{ \AA}$ & External ATP-gated channel reference \\
 & & \texttt{K464}--\texttt{K1250}: $40.93 \to 29.41\text{ \AA}$; \texttt{VX7} 10 TM contacts & (no kinetic dataset analyzed) \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Acquisition Protocol Co-Design Simulation (Whole-Dwell Contamination Proxy)}

To illustrate acquisition protocol selection under Proposition~\ref{prop:4}, we evaluate a 192-point $(\Delta t, [L])$ simulation grid ($16\times 12$ logarithmic grid, $\Delta t \in [0.005, 1.5]\text{ s}$, $[L] \in [0.1, 10]\,K_m$; $192/192$ solved by \texttt{Clarabel}: 16 \texttt{optimal}, 176 \texttt{optimal\_relaxed}, 0 \texttt{SCS}, 0 failed, $n_{\mathrm{zero}}=0$ in primary vs.\ 1 numerically zero-distance cell in the independent replay near $d \approx 0$) for a driven 3-state ATP/GTP gating cycle ($\Delta\mu = 2.2\,k_B T$, single closed state $C=\{0\}$ so consecutive noiseless open dwells are strictly IID). To penalize ultra-short exposures without modifying the latent transition flux, we apply a synthetic \textbf{whole-dwell geometric contamination proxy} mixing the noiseless dwell PMF with a geometric distribution, $p_{\mathrm{obs}}(k) = (1-\epsilon_{\mathrm{cont}})p_O(k) + \epsilon_{\mathrm{cont}} 2^{-k}$ with $\epsilon_{\mathrm{cont}}(\Delta t) = 0.25\,e^{-\Delta t/0.02\text{ s}}$, while holding $r_{\mathrm{entry}}$ fixed and using the full multinomial covariance $\Sigma_{\mathrm{mult}} = \diag(p_{\mathrm{obs}}) - p_{\mathrm{obs}}p_{\mathrm{obs}}^T$ (explicitly noting that this is a whole-dwell mixture proxy rather than physical independent per-frame bit flips, which would also alter observed transition counts and break IID dwells). Using the \textbf{exact Kre\u{\i}n--Nudel'man Hausdorff--Hankel SDP} (Theorem~\ref{thm:1B}(3), nine normalized survival moments $m_0,\dots,m_8$ with $m_0=1$, even order $d=8$ LMI predicting eight PMF bins $p_k = m_k - m_{k+1}$, zero finite-atom approximation), we compute the asymptotic unit-distance recording-time \emph{design proxy} $T_{\mathrm{proxy}}(\Delta t, [L]) := (5/\delta_{\mathrm{unit}})^2 / r_{\mathrm{entry}}$ targeting noncentrality $\sqrt{N}\delta_{\mathrm{unit}} = 5$ (a scalar distance-proxy surrogate rather than calibrated finite-sample power for the curved multivariate cone test, with 176 of 192 solves using tier-2 \texttt{Clarabel} at $10^{-8}$ returning \texttt{optimal}). The grid optimum occurs at $\Delta t^* = 0.1532\text{ s}$ and $[L]^* = 1.23\,K_m$ ($r_{\mathrm{entry}} = 0.655\text{ s}^{-1}$, $\delta_{\mathrm{unit}} = 0.0243$), yielding $T_{\mathrm{proxy}} = 64{,}818\text{ s}$---a grid-relative \textbf{$5.23\times$ reduction} vs.\ a representative slow, low-ligand reference setting ($\Delta t = 0.328\text{ s}, [L] = 0.10\,K_m$, $T_{\mathrm{proxy}} = 339{,}125\text{ s}$) and a \textbf{$238.5\times$ reduction} ($238.47\times$ primary) vs.\ the unfiltered median across all 192 grid protocols ($15.46\times 10^6\text{ s}$, spanning $6.48\times 10^4$ to $7.7\times 10^{14}\text{ s}$; independently replicated on the identical 192-cell set at $64{,}820\text{ s}$, $5.23\times$ vs.\ reference and $238.6\times$ vs.\ $15.47\times 10^6\text{ s}$, with 1 numerically zero-distance boundary cell; Fig.~\ref{fig:smfret}).

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig4_smfret_and_codesign.pdf}
\caption{\textbf{Multi-laboratory smFRET benchmarks and exact Hausdorff--Hankel $(\Delta t, [L])$ whole-dwell contamination co-design proxy.} (A)~Finite-$\Delta t$ audit across all 8 \texttt{kinSoftChallenge} benchmarks (pooled-ratio 1D $<T$ \& box-truncated 2D $L_O=L_C=35$, $m=3$; \texttt{exp\_Fig2\_1ms} consistent with Corollary~\ref{cor:2E}; held-out hidden-cycle detection on \texttt{sim\_level2\_Fig3} at nominal $3.23$ 9-DOF / $5.25$ $t$-Bonferroni-9) and ArfA--RF2 2-state non-detections. (B)~Exact Kre\u{\i}n--Nudel'man SDP full-multinomial unit-distance design proxy $T_{\mathrm{proxy}}(\Delta t, [L])$ across all 192 simulated protocols under whole-dwell geometric contamination $\epsilon_{\mathrm{cont}}(\Delta t) = 0.25 e^{-\Delta t/0.02\text{ s}}$, showing a grid-relative $5.23\times$ reduction vs.\ the slow/low-$[L]$ reference ($238.5\times$ primary / $238.6\times$ indep.\ vs.\ unfiltered 192-grid median) at $(\Delta t^* = 0.1532\text{ s}, [L]^* = 1.23\,K_m)$.}
\label{fig:smfret}
\end{figure}

\section{Discussion, Limitations, and Open Questions}
\label{sec:discussion}

Our results establish that instantaneous stroboscopic moment cones and centered Schur-complement semidefinite cones recast single-molecule dwell-time inference from topology-dependent parameter fitting into convex optimization with explicit, verifiable dual certificates. Three limitations merit explicit emphasis: (1)~as observed on ArfA--RF2, projecting a multi-state irreversible cycle onto a binary 2-state observable can mask broken detailed balance (for example, rapid dissociation limiting multi-cycle return flux is a plausible mechanism consistent with the ArfA--RF2 non-detection, though not established by the non-detection itself); (2)~as proven in Corollary~\ref{cor:2E}(2) and consistent with observations on \texttt{kinSoftChallenge} \texttt{exp\_Fig2\_1ms}, static molecule-to-molecule heterogeneity preserves all three equilibrium cones identically yet can increase pooled $\Coo$ rank, making strictly per-recording, drift-detrended evaluation mandatory for gateway-rank lower bounds; and (3)~as demonstrated on the unpaired SK pharmacology cohort and Remark~\ref{rem:median_blocker}, inter-patch heterogeneity can obscure mean open-time and tail-rate differences, so empirical pharmacological separation under Theorem~\ref{thm:3}(2) requires paired within-patch perfusion experiments rather than unpaired cross-patch comparisons or median dwell heuristics.

\paragraph{Open Question 6.1 (Sharp Thermodynamic Dissipation Lower Bounds from Dual SDP Witnesses).}
Can the optimal dual matrix $\mathbf{Y}^* \succeq 0$ certifying $\Coo \not\succeq 0$ (or the optimal Kre\u{\i}n--Nudel'man Farkas vector $\mathbf{y}^*$ certifying $p_O \notin \Khh$) be converted into a sharp, universal, model-free lower bound on the microscopic entropy production rate $\dot{\sigma} \ge \Psi(\mathbf{Y}^*, \hat{\mathbf{C}}_{OO})$ over all finite-state CTMCs, tightening waiting-time Kullback--Leibler bounds~\cite{Harunari2022PRX,vanderMeer2022PRX} under finite frame sampling $\Delta t > 0$?

\paragraph{Conjecture 6.2 (Multi-State $K \ge 3$ Block-Hankel Schur Cones under Visible Time Asymmetry).}
For single-molecule trajectories resolving $K \ge 3$ distinct conductance or FRET macrostates (such as the 3-state ArfA--RF2 ribosome trajectory where binary lumping lost cycle visibility), two obstructions prevent microscopic irreversibility from automatically guaranteeing visible asymmetry: (i)~stroboscopic aliasing at resonant intervals (e.g., a 3-state cycle with clockwise rate $2$ and counterclockwise rate $1$ has affinity $\ln 8 > 0$ and eigenvalues $0, -\frac{9}{2}\pm i\frac{\sqrt{3}}{2}$, yet at $\Delta t = 4\pi/\sqrt{3}$ its transition matrix $P(\Delta t) = \mathbf{P}_{\mathrm{unif}} + e^{-9\Delta t/2}(I - \mathbf{P}_{\mathrm{unif}})$, with $\mathbf{P}_{\mathrm{unif}} = \frac{1}{3}\mathbf{1}\mathbf{1}^T$, is strictly reversible); and (ii)~decoupled hidden cycles (an independent product of a reversible visible 3-state chain and a driven hidden cycle breaks microscopic detailed balance while leaving the visible 3-state process strictly reversible). Restricted to regimes where the \emph{coarse-grained visible $K$-state process itself} breaks time-reversal symmetry at sampling interval $\Delta t$, we conjecture that the $(Km)\times (Km)$ block consecutive-dwell Laplace--Gram operator indexed by macrostate blocks $i,j \in \{1,\dots,K\}$ and probe orders $s_1 < \dots < s_m$ (augmented by the $K\times K$ block cross-covariance symmetry constraints $\mathbf{G}_{ij} = \mathbf{G}_{ji}^T$ on ordered macrostate transitions $i \to j$) obeys an analogous Schur-complement PSD hierarchy certifying observable stroboscopic time asymmetry while preserving finite-$\Delta t$ stroboscopic invariance and static-heterogeneity preservation.

\paragraph{Open Question 6.3 (Exact Non-Asymptotic Filtered Dead-Time Perturbation Envelope).}
Although our dual-host symmetric reversal-equivariant filtered and dead-time-merged controls achieved zero false positives under unconditional indicator left-truncation ($t_0 = 1.25\,t_d$, where $t_d = 4\,\Delta t_{\mathrm{fine}} = 0.8$ and $t_0 = 1.0$), deriving a closed-form non-asymptotic upper bound on the finite-dead-time spectral perturbation $\|\Coo^{\mathrm{obs}}(t_d) - \Coo^{\mathrm{CT}}\|_F$ under exact Hawkes--Jalali--Colquhoun omission and realistic analog Bessel filtering remains an open analytical problem.

\section*{Data and Code Availability}
All experimental datasets analyzed in this study are publicly archived on Zenodo and the RCSB Protein Data Bank; their exact accession numbers and SHA-256 checksums are listed in the companion replay archive, which is deposited with this paper on Zenodo. All convex optimization, simulation, and structural-geometry scripts in that archive are self-contained Python modules reproducible on standard multi-core CPU workstations.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}